\documentclass[12pt]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage[letterpaper,top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{tikz,etoolbox}
\usepackage[affil-it]{authblk}
\usepackage[
 backend=biber,style=alphabetic,sorting=nyt,maxnames=99,
 giveninits=true,doi=true,url=false,isbn=false,eprint=true
]{biblatex}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{
 pdftitle={Global regularity for the periodic De Gregorio equation with finitely many zeros},
 pdfauthor={Zhenyu Sun},
 pdfkeywords={De Gregorio equation, Hilbert transform, vortex stretching, Fisher information, global regularity}
}

\AtBeginBibliography{\raggedright}
\DeclareFieldFormat{doi}{\mbox{\mkbibacro{DOI}\addcolon\space\href{https://doi.org/#1}{\nolinkurl{#1}}}}
\definecolor{ink}{HTML}{172F42}
\definecolor{jade}{HTML}{006B67}
\definecolor{rust}{HTML}{A14724}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\,d}
\newcommand{\fp}{\operatorname{fp}}
\newcommand{\pv}{\operatorname{pv}}
\newcommand{\sg}{\operatorname{sgn}}
\newcommand{\D}{\mathcal D}
\newcommand{\F}{\mathcal F}
\newcommand{\calE}{\mathcal E}
\newcommand{\la}{\lesssim}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\sH}{\mathsf H}
\newcommand{\Act}{\mathcal Z}
\newcommand{\Sel}{\mathcal U}
\newcommand{\Centers}{\mathcal S}
\newcommand{\gam}{\gamma}

\title{Global regularity for the periodic De Gregorio equation\\with finitely many zeros}
\author{Zhenyu Sun}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We present an argument for global regularity of the periodic De Gregorio equation when the smooth initial vorticity has finitely many zeros. The a priori estimate works in both time directions, allows arbitrary mean and includes isolated zeros of infinite order. In particular, all real analytic data give global smooth solutions. The constants depend on the number and spacing of the zeros and on lower bounds for the vorticity magnitude away from them.

Two moments play different roles. An ordered integral of the positive and negative parts controls the strain at expanding zeros. A function transported by the same flow supplies a linear profile even at a flat zero. To estimate the Fisher information we assign each contributing arc to just one crossing and compare all the resulting moments together. For four simple zeros of mean-zero vorticity we also give a direct cancellation argument. A calculation at the initial time shows that the two local minima of a primitive can exchange their order.
\end{abstract}
\begingroup
\makeatletter
\patchcmd{\l@section}{1.0em}{.40em}{}{}
\makeatother
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{intro}
Removing the transport term from the De Gregorio equation makes the mechanism of blowup particularly simple. In the mean-zero Constantin--Lax--Majda model~\cite{CLM}, the vorticity $w$ and the strain $q=Hw$ satisfy
\[
 \partial_t(q+iw)=\tfrac12(q+iw)^2 .
\]
A zero of $w$ with positive strain gives a pole at a finite positive time. What becomes of this zero when the flow transports the vorticity?

On $\T=\R/(2\pi\mathbb Z)$ we use the normalization
\begin{equation}\label{mainDG}
 w_t+uw_x=qw,\qquad q=u_x=Hw,\qquad \int_\T u\dd x=0 ,
\end{equation}
where $H e^{ikx}=-i\sg(k)e^{ikx}$ and $\sg(0)=0$. The last condition fixes the freedom of time-dependent translation. The spatial mean $m=(2\pi)^{-1}\int_\T w$ is constant, since its derivative is $\pi^{-1}\int_\T wHw=0$.
Let $X_t(t,\alpha)=u(t,X(t,\alpha))$, $X(0,\alpha)=\alpha$. The Jacobian $J=X_\alpha$ and the vorticity obey the same scalar equation along a trajectory. Differentiation of~\eqref{mainDG} gives one more cancellation,
\begin{equation}\label{B-flow}
 J_t=q(t,X)J,\qquad w(t,X)=w_0J,\qquad
 D_t w_x=wq_x,\qquad D_t=\partial_t+u\partial_x .
\end{equation}
A zero thus moves with the fluid and keeps its slope. This is useful at a simple zero. At a zero of infinite order the conserved slope gives no information about the size of the vorticity nearby.

De Gregorio introduced~\eqref{mainDG} in~\cite{DG90,DG96}. The numerical evidence and continuation results of Okamoto, Sakajo and Wunsch~\cite{OSW} motivate the following question.
\begin{conjecture}\label{conj}
Every real $w_0\in C^\infty(\T)$ gives a unique solution of~\eqref{mainDG} in $C^\infty(\R\times\T)$.
\end{conjecture}

\subsection{The finite-zero estimate}\label{finite}
The distinction we make is between degeneracy of a zero and accumulation of zeros. Let $Z(0)=\{x:w_0(x)=0\}$ and $Z(t)=X(t,Z(0))$. For a finite nonempty zero set let $K_Z$ be its cardinality and $\Delta_0$ the least distance between consecutive zeros on the periodic lift. Thus $\Delta_0=2\pi$ if there is just one zero. Put
\[
 \mu_0(\rho)=\min\left\{1,\inf_{\dist_\T(x,Z(0))\ge\rho}|w_0(x)|\right\},
 \qquad \rho>0,\qquad \inf\varnothing=+\infty .
\]
For a fixed profile this is positive at every positive radius.

\begin{theorem}[Finite zero set]\label{B-global}\label{claimfinite}
Let $w_0\in C^\infty(\T;\R)$ have a finite nonempty zero set. For every $T>0$ and every $0\le t\le T$ in the forward smooth lifespan,
\begin{equation}\label{B-goal}
 \sup_{0\le s\le t}\|w(s)\|_{H^3}
 +\int_0^t\sum_{z\in Z(s)} |q(s,z)|\dd s\le C .
\end{equation}
The constant depends only on $T$, $K_Z$, an upper bound for $\|w_0\|_{H^3}$, a positive lower bound for $\Delta_0$ and positive lower bounds for $\mu_0(\rho)$ at fixed positive radii. No restriction is imposed on the mean or on the order of any zero. The solution exists uniquely and is smooth for all real times.
\end{theorem}

For uniformity over a family, one can prescribe a common positive lower bound for $\mu_0(\rho)$ at each fixed $\rho>0$. The proof uses only finitely many of these bounds for given $T$ and given data bounds. In particular it uses no positive lower bound on a slope. For example, take
\begin{equation}\label{degeneration}
 w_0^{(\nu)}(x)=\sin x\,(\nu+\sin^2 x)(\cos x-1/3)^2,\qquad 0\le\nu\le1 .
\end{equation}
The two simple crossings become cubic at $\nu=0$, while the two contacts remain quadratic. The four locations are fixed and $|w_0^{(\nu)}|\ge |w_0^{(0)}|$, so one constant suffices for the whole family.

\begin{corollary}\label{analytic}
Every real analytic periodic initial vorticity gives a global smooth solution.
\end{corollary}
\begin{proof}
A nonzero analytic function has isolated zeros, hence only finitely many on the circle. If it has no zeros, the one-sign result of Lei, Liu and Ren~\cite{LLR} applies, since $\sqrt{|w_0|}$ is smooth. The zero solution is stationary.
\end{proof}
The conclusion concerns smooth existence. The estimate gives no lower bound on the width of a strip of analyticity.

\subsection{What a sign change costs}\label{history}
For strictly positive vorticity one can read a conservation law directly from~\eqref{B-flow},
\[
 \frac{d}{dt}\int_\T\frac{w_x^2}{w}\dd x
     =2\int_\T w_x H w_x\dd x=0 .
\]
This is the Fisher information underlying the one-sign estimate of~\cite{LLR}. With $|w|$ in the denominator, the source acquires the factor $\sg w$. Skew-adjointness still cancels the pairs of equal sign. The uncancelled pairs have a zero between them. A simple zero $z$ also contributes a logarithmic divergence, since
\[
 \frac{w_x^2}{|w|}(z+x)=\frac{|w_x(z)|}{|x|}+O(1).
\]
By~\eqref{B-flow} the coefficient to be subtracted is independent of time. We write $\F$ for the resulting finite part.

There is a useful asymmetry between the two orders in which a pair of signs can occur. In the derivative of $\F$, a negative point followed by a positive point gives a positive term with kernel proportional to the inverse cube of the distance. Reversing the signs reverses the contribution. The unfavorable order suggests placing an inverse-square moment at each upward crossing. But a point can contribute to several such moments, and the estimate of a single moment by $\F$ has sharp coefficient one. This is why we shall need two different ways of assigning the vorticity to the zeros.

\subsection{Two uses of the moments}
On a sign arc, an open interval between consecutive zeros on the lift, the sign is constant. At a zero $z$ write
\[
 s_z=|w_x(z)|,\qquad
 \sigma_z=\tfrac12\big(\sg w(z+0)-\sg w(z-0)\big),
\]
using the signs on the adjacent arcs. We write $Z_+$ for upward crossings ($\sigma_z=1$), $Z_-$ for downward crossings ($\sigma_z=-1$), and call the other zeros contacts. A crossing may have zero slope. All these designations are material.

We first use signed moments of the entire periodic lift. At a zero $b$ the moment is
\[
 B_b=\fp\int_\R \frac{\sg(x)w(b+x)}{x^2}\dd x .
\]
A coefficient of $3/4$ in front of $B_b$ cancels the constant term in a Fourier multiplier. This gives control of the signed primitives on either side of $b$ even when several sign changes intervene. For this purpose one may count a point several times. In the final energy inequality, every contributing arc will instead be assigned to exactly one crossing. This gives back the coefficient one in the Hardy estimate. A positive semidefinite matrix then compares the interactions of all the assigned pieces at once.

Both steps need a separate estimate at expanding zeros. To see why a simple crossing is special, suppose $w_0(z_0+\xi)=c_j\xi^j+O(\xi^{j+1})$. The corresponding coefficient at $X(t,z_0)$ is $c_jJ(t,z_0)^{1-j}$. For $j>1$ it can become small just where the flow expands most. We shall insert a linear term in an auxiliary function transported by the same flow. The velocity will still be computed from $w$. An ordered integral with kernel $(y-x)^{-4}$, taken over $x<y$, measures how much vorticity of one sign can approach the inserted term of the other sign. The error to be estimated is due to the difference between the true strain and the Hilbert transform of the auxiliary function.

Section~\ref{four} illustrates the problem of choosing a center even for four simple zeros. Sections~\ref{sec:B2}--\ref{sec:B4} select the centers and estimate the ordered integral. Sections~\ref{sec:B5} and~\ref{sec:B6} use the signed moments to control distortion of the flow. Sections~\ref{sec:B7}--\ref{sec:B9} make the disjoint assignment and prove Theorem~\ref{B-global}. The four-crossing argument in Sections~\ref{sec:selection4}--\ref{A-last} replaces the simultaneous comparison by a cancellation between three consecutive crossings.

\section{Two minima on one circle}\label{four}

\subsection{Continuation and the choice of a zero}\label{state}
We use local well-posedness in $H^1$ and persistence of higher regularity as in~\cite[Proposition~3.1]{HQS} and~\cite{JSS}. A bound in $H^3$ gives a common positive lifespan at all restart times. To pass from a velocity vanishing at the origin to~\eqref{mainDG}, replace $w(t,x),u(t,x)$ by
\[
 w(t,x+s(t)),\qquad u(t,x+s(t))-s'(t)
\]
with $s(0)=0$ and $s'$ the spatial mean of $u$. Conversely take $s'=u(t,s)$ to fix the origin. These translations preserve the vorticity norms.

When both signs occur, a finite set of material points may suffice for continuation. Suppose $a_1,b_1,\ldots,a_N,b_N$ are distinct material zeros in cyclic order, with $w\le0$ on $(a_j,b_j)$ and $w\ge0$ on $(b_j,a_{j+1})$, indices taken cyclically. Let $32d_j$ be the shorter of the two arc lengths meeting at $a_j$, and use circle balls to define
\[
 L_-(t)=1+\max_j\sup_{d_j\le r\le\pi}
                  \frac1r\int_{B(a_j,r)}|w(t,x)|\dd x .
\]
For arbitrary mean, on a smooth interval $[0,T)$ with $T<\infty$, the continuation tests of~\cite[Theorems~7.1 and~8.1]{S3} give
\begin{equation}\label{criterion}
 \begin{aligned}
 \text{smooth extension past }T
   &\ \Longleftrightarrow\ \int_0^T L_-(t)\dd t<\infty\\
   &\ \Longleftrightarrow\ \int_0^T\sum_j |q(t,a_j(t))|\dd t<\infty .
 \end{aligned}
\end{equation}
For simple zeros the second test was proposed by Chen~\cite[Section~7]{Chen}. The partition in~\eqref{criterion} allows infinitely many interior contacts. Theorem~\ref{B-global} imposes finiteness on the whole zero set and bounds the norm directly, including when there is no sign change.

For the discussion of minima take $m=0$. Then $f=Hu$ satisfies $f_x=-w$. At a zero $a$, integration by parts in $q(a)=(2\pi)^{-1}\pv\int_\T w(x)\cot((a-x)/2)\dd x$ gives
\begin{equation}\label{min}
 4\pi q(a)=\int_\T [f(x)-f(a)]\csc^2\!\frac{x-a}{2}\dd x .
\end{equation}
The difference vanishes to second order. At a global minimum it also has one sign on the entire circle. A material point that stays a global minimum up to a finite time has bounded strain~\cite[Lemma~9.1]{S3}. This explains why two complementary arcs of opposite weak signs suffice for global regularity at mean zero~\cite[Theorem~1.2]{S3}.

The same choice of origin enters the positive-strain results of~\cite{S1,S2}. When precisely one initial zero has positive strain, the mean-zero pressure inequality keeps all other strains at zeros nonpositive. Thus the minimum in~\eqref{min} is forced to stay at the distinguished label. The argument in~\cite{S1} assumes vanishing slope there. For a simple zero, the proof in~\cite{S2} uses powers $\beta<2$ of a cotangent weight and the conserved coefficient of $(2-\beta)^{-1}$ to obtain forward global regularity.

\subsection{An asymmetric profile}
With four simple zeros, the primitive has two local minima. Symmetry can fix each separately or force their values to agree, as in~\cite[Corollary~1.3 and Theorem~9.2]{S3}. To see what can happen without symmetry, consider
\begin{equation}\label{ex}
 w_0(x)=-\sin(2x)\left(1+\tfrac12\cos x+\tfrac14\sin x\right).
\end{equation}
The factor in parentheses is at least $1-\sqrt5/4$. The mean-zero primitive and the strain are
\begin{align*}
 f_0(x)&=-\tfrac12\cos 2x-\tfrac14\cos x-\tfrac1{12}\cos 3x
          +\tfrac18\sin x-\tfrac1{24}\sin 3x,\\
 q_0(x)&=\cos 2x+\tfrac14(\cos x+\cos 3x)-\tfrac18(\sin x-\sin 3x).
\end{align*}
The four critical values in Figure~\ref{fig} are distinct. Only the identity isometry fixes all four points, so $f_0$ has no other symmetry. The strains there are
\[
 (q_0(0),q_0(\pi/2),q_0(\pi),q_0(3\pi/2))
   =(\tfrac32,-\tfrac54,\tfrac12,-\tfrac34).
\]
Both minima have positive strain, although the integrand in~\eqref{min} changes sign at the higher minimum.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[gray!48,thin] (0,0)--(13.5,0);
\foreach \x/\markname in {0/{0},3.375/{\pi/2},6.75/{\pi},10.125/{3\pi/2},13.5/{2\pi}}{
 \draw[gray!55,densely dotted] (\x,-1.68)--(\x,1.35);
 \node[below,ink] at (\x,-1.69) {$\markname$};
}
\draw[rust!65,densely dashed] (0,-.3)--(6.75,-.3);
\draw[jade,very thick,domain=0:360,samples=241,smooth,variable=\t]
 plot ({13.5*\t/360},{1.8*(-.5*cos(2*\t)-.25*cos(\t)-cos(3*\t)/12+.125*sin(\t)-sin(3*\t)/24)});
\foreach \x/\y in {0/-1.5,6.75/-.3,13.5/-1.5}{\fill[rust] (\x,\y) circle(2.2pt);}
\foreach \x/\y in {3.375/1.2,10.125/.6}{\fill[jade] (\x,\y) circle(2.2pt);}
\node[below right,rust] at (.63,-1.31) {$-5/6$};
\node[below,rust] at (6.75,-.33) {$-1/6$};
\node[above,jade] at (3.375,1.2) {$2/3$};
\node[above,jade] at (10.125,.6) {$1/3$};
\end{tikzpicture}
\caption{The mean-zero primitive of $-w_0$ in~\eqref{ex}. The dashed line is the level $f_0(\pi)$. Points near zero contribute negatively to the strain at $\pi$.}\label{fig}
\end{figure}

\subsection{An exchange of minima}
One might still hope to choose the lower minimum at the initial time and follow it for the entire evolution. A local calculation rules this out.

\begin{prop}\label{exchange}
There are smooth mean-zero solutions with four simple zeros for which the two local minima of $f$ exchange their order while both strains are positive. The exchange can occur even when the primitive at that instant has no nontrivial isometric symmetry.
\end{prop}
\begin{proof}
Write $a_1(t)=X(t,0)$, $a_2(t)=X(t,\pi)$. The height difference is a signed mass. Transporting its interval gives
\begin{align*}
 \Delta(t)&=f(t,a_2(t))-f(t,a_1(t))=-\int_{a_1(t)}^{a_2(t)}w(t,x)\dd x,\\
 \Delta'(t)&=-2\int_{a_1(t)}^{a_2(t)}w(t,x)q(t,x)\dd x .
\end{align*}
We want the first integral to vanish and the second to be nonzero. The extra third harmonic in
\[
 w_0(x)=-\sin(2x)
 \left(1+\tfrac{3}{16}\cos x+\tfrac{5}{16}\cos 3x+\tfrac14\sin x\right)
\]
allows these conditions to be separated. The factor in parentheses is at least $1/4$. For $S=\{1,2,3,5\}$ and $(c_1,c_2,c_3,c_5)=(-1/16,1,3/32,5/32)$,
\[
 w_0=-\sum_{k\in S}c_k\sin kx-\tfrac18(\cos x-\cos 3x),\qquad
 q_0=\sum_{k\in S}c_k\cos kx-\tfrac18(\sin x-\sin 3x).
\]
In particular $w_0$ has mean zero. The values of $f_0$ at
$0,\pi/2,\pi,3\pi/2$ are $-1/2,2/3,-1/2,1/3$, respectively. The maxima have different heights and the minima have different second derivatives, $3$ and $1$. Thus all four points must be fixed by any symmetry. The strains at the minima are $19/16$ and $13/16$.

In the product $w_0q_0$ the two cross terms have equal and opposite integrals by orthogonality of the sine and cosine systems separately on $[0,\pi]$. The product involving only the odd cosine modes and their transforms integrates to zero. Symmetrizing the remaining sum replaces $\sin jx\cos kx$ by $\tfrac12\sin((j+k)x)$. Only terms with one index equal to $2$ survive. Hence
\[
 \Delta(0)=0,\qquad
 \Delta'(0)=4c_2\left(\frac{c_1}{3}+\frac{c_3}{5}+\frac{c_5}{7}\right)
            =\frac{17}{210}.
\]
Local existence on both sides of zero and continuity of the two strains give the exchange. One may start the solution at a slightly earlier time.
\end{proof}

The computation exhibits one exchange. It gives no bound on the number of exchanges in a finite interval. The general proof below makes no choice between the two minima. In the special case of four crossings there is a second way to avoid this choice,
\begin{equation}\label{threeweights}
 \underbrace{\tfrac12-1+\tfrac12}_{\text{up, down, up}}=0,\qquad
 \underbrace{-1+\tfrac12-1}_{\text{down, up, down}}=-\tfrac32 .
\end{equation}
These are the weights of a pair straddling three zeros when the moment correction at each upward crossing is halved. Section~\ref{A-last} explains why one can afford this change of coefficient precisely when the Fisher information becomes large.

\subsection{Scope of the problem}
Three features of~\eqref{mainDG} enter the proof. First, the exact coefficient of transport is needed for the conservation of slopes. With transport $a u w_x$ and flow $\dot X_a=a u(t,X_a)$, a zero instead satisfies
\[
 \frac{d}{dt}w_x(t,X_a(t,z_0))
   =(1-a)q(t,X_a(t,z_0))\,w_x(t,X_a(t,z_0)).
\]
The datum $-\sin x$ is stationary for $a=1$ and leads to blowup for every $0<a<1$ by~\cite[Theorem~1.1]{HQS}. For $a\ge1/2$, \cite[Theorem~1.4]{HQS} gives global existence for odd data nonpositive on $(0,\pi)$ under an additional condition at the origin and nonpositive strain at every interior zero.

Second, both smoothness and periodicity matter. Chen~\cite{Chen} proved global existence for smooth odd data of one weak sign on a half-period and constructed periodic blowup in $C^\alpha$ for every $0<\alpha<1$. Chen, Hou and Huang~\cite{CHH} constructed smooth compactly supported blowup data on the line. In Section~\ref{sec:B3} periodic copies of the two signs will control the total mass.

Finally, global existence allows growth of Sobolev norms as $|t|\to\infty$. The stability results near the ground states in~\cite{JSS,LLR} require additional hypotheses. For the four-crossing stationary solution $-\sin 2x$, Guo and Jiu~\cite{GJ} distinguish different classes of perturbations. The nonlinear instability result of Pascual-Caballo~\cite{PC} allows perturbations arbitrarily small in $H^2$ to leave a fixed $H^1$ neighborhood of $-\sin(nx)$ for every $n\ge2$. This is compatible with smooth existence at all finite times.

In what follows, a subscript $z$ on a field denotes evaluation at the moving zero $z(t)$ unless it denotes a derivative explicitly. All inequalities are first proved on compact intervals of smooth existence. The notation $A\la B$ means $A\le CB$, and $C$ may change from line to line. We keep track of which data enter the constants when we restart the estimates.

\section{Expanding zeros and the choice of centers}\label{sec:B2}\label{proofB}

A bound from above on the strain at the two ends of a sign arc has
a useful consequence for the whole arc. To see this, write
$D_t=\partial_t+u\partial_x$ and let $u_n$ be the Fourier
coefficients of $u$. The pressure in the evolution of the strain is
\[
 P(x)=2\sum_{k\ge1}(2k-1)
       \left|\sum_{n\ge k}u_ne^{inx}\right|^2 .
\]
With $y(t,\alpha)=J(t,\alpha)^{-1/2}$, the two forms of the pressure
identity \cite{BKP,S2} that we need are
\begin{equation}\label{B-pressure}
 \begin{aligned}
 D_t q&=\tfrac12(q^2-w^2+m^2)-P,\\
 y_{tt}+\tfrac14m^2y&=\frac{w_0(\alpha)^2}{4y^3}
                         +\tfrac12 P(t,X)y .
 \end{aligned}
\end{equation}
Indeed $H(wHw)=(q^2-w^2+m^2)/2$ by squaring $w+iHw$,
whose negative Fourier coefficients vanish. Since $w_x=-Hu_{xx}$,
the transport terms in $D_t q$ give $uu_{xx}+H(uHu_{xx})$.
In the negative of this expression the terms with frequencies
of like sign cancel. Collecting the two orders of $n,-j$ for
$n,j>0$ gives the coefficient $2\min(n,j)^2$ on
$u_n\overline{u_j}e^{i(n-j)x}$. Summing
$\min(n,j)^2=\sum_{k\le\min(n,j)}(2k-1)$ gives $P$.
The second equation follows from $y_t=-q(t,X)y/2$ and
$w(t,X)=w_0/y^2$.

\subsection{Intervals with a fixed set of active labels}

Write $q_z(t)=q(t,z(t))$, and similarly for $P_z$. At any material zero,
\begin{equation}\label{B-ric}
 q_z'=\tfrac12(q_z^2+m^2)-P_z .
\end{equation}
Divide the time under consideration, up to $T$, into intervals of
length at most $\tau=1/(100(1+m^2))$. At the start of each interval
mark the zeros with $q_z>1$ as active. Remove a mark when $q_z$ first
falls to one, and leave it off for the rest of this interval.
An unmarked zero has $q_z\le2$. Indeed, on a passage from one to two,
\eqref{B-ric} bounds the derivative above by $(4+m^2)/2$, leaving
insufficient time for the passage.

Cut the interval at the removal times. Each of the resulting at most
$K_Z+1$ intervals will be called a stage. We restart the time variable
and the flow at the beginning of a stage, using $w_0,q_0$ for the data
there. Constants on the stage may depend on the bounds in
Theorem~\ref{B-global} for these data. The active labels form a fixed
set $\Act$, with $Q=q_z\ge1$ for $z\in\Act$. All bounds extend to the
two endpoints of the stage by continuity.

At an active label, the size of $Q(s)$ imposes a lower bound at
earlier times. For $0\le v\le s$,
\begin{equation}\label{B-back}
 Q(v)\ge\frac{Q(s)}{1+(s-v)Q(s)/2}-\frac{m^2}{2}(s-v).
\end{equation}
In fact, put $A(b)=Q(s-b)$ and $B(b)=Q(s)/(1+bQ(s)/2)$.
Then $(A-B)'+(A+B)(A-B)/2=P_z(s-b)-m^2/2$ with zero initial
difference. The damping is nonnegative, proving \eqref{B-back}.
Since $Q(s)\ge1$ and $s-v\le\tau$, the correction costs at most
half the first term. Integration gives
\[
 \int_v^s Q(\theta)\dd\theta
 \ge 2\log(1+(s-v)Q(s)/2)-m^2\tau^2/4 .
\]

\begin{lemma}\label{B-omit}
On a sign arc with two inactive endpoints, $|w|$ is bounded throughout
the stage by a constant determined at its start.
\end{lemma}
\begin{proof}
Set $a=|m|/2$, $c(t)=\cos(at)$ and $\sigma=\tan(at)/a$,
with $\sigma=t$ if $a=0$. Write $y=cY_0(\sigma)$ on a trajectory.
Since $\sigma'=c^{-2}$, \eqref{B-pressure} gives
\[
 Y_0''=\frac{w_0^2}{4Y_0^3}+\frac{c^4}2 P(t,X)Y_0,\qquad
 Y_0(0)=1,\quad Y_0'(0)=-q_0/2 .
\]
Thus $Y_0$ is convex. On one-sided neighborhoods of the two
endpoints, $q_0\le3$ since $q_0\le2$ at the endpoints and
$\|q_0'\|_\infty\la\|w_0\|_{H^3}$. We can fix a common radius $\rho$
from this bound. On these neighborhoods $Y_0\ge1-3\sigma/2\ge1/2$,
as $c\ge1/2$ and $\sigma\le 2\tau$ on the stage.

On the remaining labels of the arc, $|w_0|\ge\mu_0(\rho)>0$.
While $Y_0$ decreases,
\[
 \frac{d}{d\sigma}\left((Y_0')^2+\frac{w_0^2}{4Y_0^2}\right)
 =c^4P(t,X)Y_0Y_0'\le0 .
\]
By convexity any decrease occurs at the beginning. Hence
$Y_0\ge |w_0|/(w_0^2+q_0^2)^{1/2}$ throughout, also when $Y_0$
starts by increasing. The identity $w(t,X)=w_0/(cY_0)^2$ proves
the bound.
\end{proof}

We call these arcs omitted. If $\Act$ is empty, the lemma bounds
$\|w\|_\infty$, and the last estimate of Section~\ref{sec:B4}
then bounds $\|w\|_{H^3}$. In what follows $\Act\ne\varnothing$.

\subsection{Principal arcs and retained zeros}\label{B-selection}

A sign arc is principal if at least one endpoint is active. Read the
principal arcs in cyclic order, passing over the omitted arcs. When
two consecutive entries have different signs, retain the first actual
crossing in the closed gap between them with the prescribed change
of sign. Such a crossing exists even if the gap is a single point.
Retain no other zeros. Denote the retained upward crossings by $\Sel$.
We shall use full signed moments at the centers
\[
 \Centers=\Sel\cup\Act
\]
and one-sided moments at the points of $\Sel$. An active contact,
for instance, occurs only in the first construction.

The retained crossings record exactly the sign changes seen from
principal arcs. Thus for two principal points $x<y$ on the lift,
\[
 \sum_{\substack{x<z<y\\ z\ \mathrm{retained}}}\sigma_z
 =\tfrac12\big(\sg w(y)-\sg w(x)\big).
\]
If there is only one principal sign, the sum is empty. Otherwise
the retained crossings alternate. Each open interval between them
contains a nonempty run of principal arcs of the sign prescribed by
its left crossing. Its closure contains an active endpoint of one
of these arcs.
It follows that two principal points of the same sign in distinct
such intervals have an active zero between them. Indeed an entire
interval of the other sign intervenes.

\subsection{A trace estimate for the pressure}

The pressure controls differences of both $u$ and $f=Hu$ from their
values at any base point $B$. Write
\[
 L(s)=\frac{(u+if)(B+s)-(u+if)(B)}s=V(s)+iG(s)
\]
with the continuous value at zero. Since
$(e^{inz}-1)/z=i\int_0^n e^{i\xi z}\dd\xi$, the analytic extension
to the upper half-plane is
\begin{equation}\label{B-trace}
 L(z)=2i\int_0^\infty T_{\lceil\xi\rceil}(B)e^{i\xi z}\dd\xi,
 \qquad T_k(B)=\sum_{n\ge k}u_ne^{inB}.
\end{equation}
On $k-1<\xi\le k$, the weight $1+\xi$ is comparable to $2k-1$.
Plancherel therefore gives $\|L\|_{H^{1/2}(\R)}\le C\sqrt{P_B}$.
For an interval $I$ of length $\ell\le1$ we also have
\[
 \left|\frac1\ell\int_I L(s)\dd s\right|
 \le C\sqrt{P_B\log(e/\ell)} .
\]
Indeed the absolute multiplier for averaging is bounded by
$\min(1,2/(\ell|\xi|))$. Its square integrated against
$\dd\xi/(1+|\xi|)$ is $O(\log(e/\ell))$.

\subsection{A quadratic identity on a ray}

Two different moments below lead to the same quadratic form in
logarithmic coordinates. Define
\[
 k(b)=\frac{\cosh(b/2)}{4\sinh^2(b/2)},\qquad
 \D(F)=\iint_{\R^2}(F(t)-F(v))^2 k(t-v)\dd t\dd v .
\]
Let $n$ be a compactly supported real Lipschitz function on the
positive ray with $n(0)=0$. Extend $v=-n$ by zero to the left.
Set $g=H_\R v$, with kernel $1/(\pi x)$, and $U(x)=\int_0^x g$.
We claim
\begin{equation}\label{B-oneside}
 2\pi\int_0^\infty \frac{n(x)}{x^2}\big(g(x)-U(x)/x\big)\dd x
 =-\D(F),\qquad F(\log x)=x^{-3/2}\int_0^x n .
\end{equation}

First cut $n$ off near zero. Inserting the kernel of $H_\R$ and
its primitive gives the integrand
\[
 -\frac{2n(x)n(y)}{x^2}
 \left(\frac1{x-y}-\frac1x\log\frac{|x-y|}{y}\right)
\]
on the positive quadrant, with the pole taken in principal value.
Put $r=1/x$, $s=1/y$, $\rho(r)=n(1/r)/r^2$ and
$a(r)=\int_r^\infty\rho$. The change of variables preserves the
principal value, since the two deleted lengths at an interior
pole have ratio tending to one. Symmetrizing gives the kernel
\[
 K_{\rm ray}(r,s)=rs(r+s)+r^3\log\frac{|r-s|}r+s^3\log\frac{|r-s|}s
\]
against $\rho(r)\rho(s)$. Its traces on the axes vanish and
\[
 \partial_r\partial_s K_{\rm ray}=rs(r+s)\fp\frac1{(r-s)^2}.
\]
Here $\fp(1/b^2)=-(\pv(1/b))'$ subtracts $2/\eta$ times the
value of a test function at zero when $|b|\le\eta$ is deleted.
Indeed the two logarithms give
$-3(r+s)+(r^3+s^3)\fp(1/(r-s)^2)$, and the polynomial adds
$2(r+s)$. Two integrations by parts replace $\rho(r)\rho(s)$ by
$a(r)a(s)$ against this mixed derivative. One can cut $a$ off
near the origin in making these integrations. The error on the
density side tends to zero by the vanishing axis traces and the
degree-three homogeneity of the locally integrable kernel at the
corner.

For clarity, put $t=\log r$, $v=\log s$ and
$A(t)=r^{3/2}a(r)=F(-t)$. Including the Jacobians, the kernel
off the diagonal becomes
\[
 \frac{\sqrt{rs}(r+s)}{(r-s)^2}=2k(t-v).
\]
The finite part of each row vanishes in these coordinates. In fact,
for $|r-s|>\eta$ the integral of $k(t-v)$ in $v$ equals
\[
 \frac r\eta\left(\sqrt{(1-\eta/r)_+}+\sqrt{1+\eta/r}\right),
\]
by the primitive $-1/(2\sinh(b/2))$ of $k(b)$.
Subtracting $2r/\eta$ leaves a uniformly bounded remainder tending
to zero for every $r>0$. Thus we may replace $2A(t)A(v)$ in the
integral against $k$ by $-(A(t)-A(v))^2$. This proves
\eqref{B-oneside} for the cutoffs. The passage to a limit in this
calculation is continuous in $H^1(\R)$ since
$\|A(\cdot+b)-A\|_2\le\min(2\|A\|_2,|b|\|A'\|_2)$.

Finally the cutoff on $n$ can be removed with a uniform Lipschitz
bound. The profiles and their log derivatives are $O(\sqrt x)$ at
zero and $O(x^{-3/2})$ at infinity, giving $H^1$ convergence.
On the left, the uniform H\"older bound on $g$ gives
$|g(x)-U(x)/x|\le C_\nu x^\nu$ for any fixed $0<\nu<1$.
This is integrable against $|n(x)|/x^2$ at zero and justifies the
limit there as well.

\section{An ordered interaction on the universal cover}\label{sec:B3}

The order of the two signs matters. For each positive value in
one period we include every negative value to its right on the
lift. The velocity transports the pair and also
determines the flux at zero separation. To distinguish these two
uses of the velocity, let $v$ be any smooth profile with finitely
many sign intervals, possibly separated by gaps, satisfying
$D_t v=qv$ for the velocity of $w$. Write
\[
 p=v_+,\quad n=(-v)_+,\quad M=1+\int_\T|w|,\quad
 M_v=1+\int_\T|v|,\quad m_v=\frac1{2\pi}\int_\T v .
\]
At a direct downward crossing $a$ of $v$ the positive and negative
intervals meet at a point. Denote the set of these crossings by
$Z_-^v$. Since $D_t v_x=vq_x$, their slopes have constant magnitudes
$\gam_a=|v_x(a)|$. Define
\begin{align}
 \calE(t)&=\lim_{\eta\downarrow0}\left[
 \int_{\T}p(x)\int_\eta^\infty\frac{n(x+r)}{r^4}\dd r\dd x
 -\sum_{a\in Z_-^v}\frac{\gam_a^2}6\log(1/\eta)\right],\label{B-pair}\\
 F_y(\log r)&=r^{-5/2}\int_0^r p(y-b)\dd b,\qquad
 G_x(\log r)=r^{-5/2}\int_0^r n(x+b)\dd b,\nonumber\\
 \mathcal B&=\int_{\T} n(y)\D(F_y)\dd y
             +\int_{\T}p(x)\D(G_x)\dd x.\nonumber
\end{align}
Only profiles with positive outer weight are needed.
For $e=w-v$, put $Q_e=He$ and choose $U_e$ with $U_e'=Q_e$.
For any strain $Q$ with primitive $U$ write
\[
 [Q]_{x,y}=Q(x)+Q(y)-2\frac{U(y)-U(x)}{y-x}.
\]

\begin{lemma}\label{B-ordered}\label{A-ordered}
On each interval of smooth transport,
\begin{align*}
 \calE'+\frac2\pi\mathcal B
 &\le \sum_{a\in Z_-^v}\frac{\gam_a^2}6 q_a+\mathcal E_{\rm err},\\
 \mathcal E_{\rm err}
 &=2\int_{\T}p(x)\int_0^\infty
      \frac{n(x+r)}{r^4}[Q_e]_{x,x+r}\dd r\dd x .
\end{align*}
If $|m_v|$ is bounded then $M_v^3\le C(1+\mathcal B)$, with $C$
depending only on that bound.
\end{lemma}
\begin{proof}
For small $r$, Taylor expansion at each direct downward crossing gives
\[
 \int_\T p(x)n(x+r)\dd x
 =\sum_{a\in Z_-^v}\gam_a^2\int_0^r b(r-b)\dd b+O(r^4)
 =\frac{r^3}6\sum_{a\in Z_-^v}\gam_a^2+O(r^4).
\]
The expansion is uniform on compact intervals of smooth transport.
In material coordinates each density and each volume element picks
up a factor of the flow Jacobian. Hence the bulk multiplier in the
derivative of the truncated integral is $2[q]_{x,y}$, where $y=x+r$.
Differentiating the restriction $y-x>\eta$ adds
\[
 \int_\T p(x)n(x+\eta)
   \frac{u(x+\eta)-u(x)}{\eta^4}\dd x
 \longrightarrow \sum_{a\in Z_-^v}\frac{\gam_a^2}6 q_a .
\]
The subtraction is constant in time. We split $q=Hv+Q_e$ in
the bulk only, which gives the stated error and leaves the full
strain in the flux.

By the partial fractions of the cotangent,
$[Hv]_{x,y}=\pi^{-1}\int_\R v(z)B(x,y,z)\dd z$, where
\[
 B(x,y,z)=\frac1{x-z}+\frac1{y-z}
       -\frac2{y-x}\log\left|\frac{y-z}{x-z}\right| .
\]
The poles have principal values. The combined kernel decays
cubically at infinity, so its translates may be summed together.
For either source $p$ or $-n$, the transformed Lipschitz function
is H\"older continuous of exponent $1/2$. Its bracket is
$O(r^{1/2})$ near zero, which together with the preceding expansion
justifies the limit in the bulk. Here and in the kernel calculation,
bounds used only to justify convergence may depend on the smooth
profiles on a compact time interval.

A positive source at $z>y$ contributes a nonpositive bracket,
since $1/(\cdot-z)$ is concave on $[x,y]$. A negative source at
$z<x$ has the same property by reflection. These pieces can be
integrated separately. Indeed at $z=y+b$, $b>0$, the absolute
kernel is bounded by $C/b$ for $b\le r$ and $Cr^2/b^3$ for $b>r$.
Since $p(y)=0$ when $n(y)>0$, one has $p(y+b)\le C\min(b,1)$.
Integration gives $O(r)$ for $r\le1$ and $O(1+\log r)$ for
$r\ge1$. The reflected estimate applies at the other end.

For positive sources $z<y$, fix $y$ modulo the period with $n(y)>0$
and set $r=y-x$, $s=y-z$, $\phi(r)=p(y-r)$. Thus $\phi$ vanishes
near zero. Symmetrizing in $r,s$ gives $n(y)/\pi$ times the
quadratic form on $\phi$ with kernel
\begin{align*}
 K(r,s)={}&\frac{r^{-4}-s^{-4}}{s-r}+\frac{r^{-4}}s+\frac{s^{-4}}r\\
 &-2r^{-5}\log\frac{s}{|r-s|}
  -2s^{-5}\log\frac{r}{|r-s|}.
\end{align*}
To justify the symmetrization, first restrict both variables to
$(0,N)$ and use a common deletion at the pole. In the missing
region $r<N<s$, the unsymmetrized kernel for $s\ge2r$ is
$O(r^{-2}s^{-3})$. On $r<N<s<2r$, rescaling by $N$ gives an
integral of order $N^{-3}$ since the logarithm and $1/(s-r)$
are integrable across the corner. Thus the missing integral tends
to zero for each such $y$. The symmetric kernel is integrable
against $\phi(r)\phi(s)$, by the bounds $O(r^{-3}s^{-2})$ for
$s\ge2r$ and $O(r^{-5}(1+|\log(|r-s|/r)|))$ for $s\asymp r$.

The sign of this quadratic form follows from the identity
\begin{equation}\label{B-Kxy}
 \partial_r\partial_s K=\frac{2(r+s)}{r^3s^3}\fp\frac1{(r-s)^2}.
\end{equation}
Indeed the divided difference is smooth across the diagonal.
Differentiation gives the pole coefficient $2(r^{-5}+s^{-5})$,
and the remaining terms sum to
$-2(r+s)(r^2+rs+s^2)/(r^5s^5)$. The latter cancel exactly since
\[
 r^{-5}+s^{-5}-\frac{r+s}{r^3s^3}
 =\frac{(r-s)^2(r+s)(r^2+rs+s^2)}{r^5s^5}.
\]
In particular the cancellation holds as distributions.

Integrate by parts against the primitive
$\int_0^r\phi(b)\dd b=r^{5/2}F_y(\log r)$ in each variable.
One can first multiply the primitive by a smooth cutoff at $N$
obtained by dilation. Its derivative remains bounded, and the
logarithmic profiles converge in $H^1$ since the primitive grows
at most linearly. The integrable kernel bounds above justify the
limit on the density side. In log coordinates the kernel in
\eqref{B-Kxy} now becomes $4k(t-v)$ with the row subtraction
of \eqref{B-oneside}. Thus the quadratic form is $-2\D(F_y)$.
Reflection and reversal of sign give $-2\D(G_x)$ for the negative
sources to the right of $x$. Integrating with the respective
outer weights proves the differential inequality.

Finally, let $m_+=\int_\T p$, $m_-=\int_\T n$. At radii in
$[2\pi,4\pi]$ one has $F_y(\log r)\ge m_+/(4\pi)^{5/2}$,
whereas on $[32\pi,34\pi]$ one has
$F_y(\log r)\le17m_+/(32\pi)^{5/2}$. Comparing these two intervals
in $\D$ gives $\mathcal B\gtrsim m_-m_+^2$.
If $M_v-1\ge4\pi|m_v|$ then both masses are at least
$(M_v-1)/4$. In the remaining case the mean already bounds $M_v$.
\end{proof}

\section{A transported profile at expanding zeros}\label{sec:B4}

To use Lemma~\ref{B-ordered} near a zero we need a lower bound for
the amount of one sign close to it. Even a fixed nonzero Taylor
coefficient of order greater than one can become arbitrarily small
under expansion. We shall insert a linear term in $v$ on a short
interval of labels. Its size in physical space will be determined by
the strain at the zero and by the distortion of the flow nearby.

\subsection{Estimates from the finite part}

Put
\begin{align}
 \sH&=K_0+\|w\|_{H^3},\qquad
 \F=\fp\int_{\T}\frac{w_x^2}{|w|}\dd x,\nonumber\\
 Y&=1+M+\F+K_1\log\sH,\qquad
 R(t)=\max\left(e,\sup_{0\le s\le t}Y(s)\right).\label{B-running}
\end{align}
We use $\|w\|_{H^3}=(\|w\|_2^2+\|w_{xxx}\|_2^2)^{1/2}$.
For the finite part delete a distance $\eta$ on either side of
each zero and subtract $2\sum_z s_z\log(1/\eta)$ before passing
to the limit. Choose $K_0,K_1$ sufficiently large in terms of
$K_Z$, an upper bound on the slopes and the embedding constants.
For a fixed test time $t$ write $R=R(t)$, $L=\log(eR)$ on $[0,t]$.
A power $L^C$ has fixed exponent independent of $t$.

\begin{lemma}\label{B-budget}\label{A-budget}
For $0\le s\le t$, with $W=\|w\|_\infty$, one has
\begin{align}
 M+\log\sH&\la Y,\qquad W+\|w_x\|_1\la\sqrt{MY},\nonumber\\
 \|w_x\|_2&\la\sqrt{WY}+1,\qquad
 \|q\|_\infty\la (1+W)L.\label{B-element}
\end{align}
At every zero $z$ and for $0<|x|\le1/4$,
\begin{equation}\label{B-mod}
 |w(z+x)|\la R|x|,\qquad
 |q(z+x)-q(z)|\la R|x|\log(e/|x|).
\end{equation}
\end{lemma}
\begin{proof}
Use strips of radii $k_z=\sH^{-4}\min(1,s_z)$ about the simple
zeros. At other zeros set $k_z=0$. By Rolle's theorem and
$\|w_{xx}\|_\infty\le C\sH$, a simple zero is separated from
every other zero on the lift by at least $s_z/(C\sH)>4k_z$.
The strips are disjoint. Taylor expansion on each gives
\[
 |w(z+x)|=s_z|x|+O(\sH x^2),\qquad
 \frac{w_x^2}{|w|}(z+x)=\frac{s_z}{|x|}+O(\sH).
\]
The errors are uniform since $\sH k_z\ll s_z$.

For the complement of the strips one also needs to allow zeros
of infinite order. Inside a sign arc put $g=|w|$, $G=|g'|$
and $D_0=C\sH\ge\sup|g''|$. At a point where $G>0$, take the
direction in which $g$ initially decreases and let $r$ be the
distance to the endpoint $z$ in that direction. If $G\le D_0r$,
nonnegativity and Taylor's upper bound at distance $G/D_0$ give
$g\ge G^2/(2D_0)$. Otherwise evaluation at $r$ gives
$g\ge Gr/2$, and $G\le s_z+D_0r$. Thus
\[
 \frac{G^2}g\le 2D_0+\frac{2s_z}r .
\]
At a degenerate endpoint the singular term vanishes. Integrating
off the strips gives a finite bound in terms of $\sH$, $K_Z$ and
the upper slope bound, since
$\sum_{s_z>0}s_z|\log k_z|\la1+\log\sH$.
In particular $\F$ is well defined and its initial value is bounded
in absolute value by the stage data.

Let $I$ denote the integral off the strips. The Taylor estimates
give $|\F-I|\la 1+\log\sH$. Consequently
$I+M+\log\sH\la Y$ for our choice of $K_1$. Cauchy--Schwarz
off the strips and the bounded derivative on them give
$\|w_x\|_1\la 1+\sqrt{MI}$ and $\|w_x\|_2^2\la 1+WI$.
Integrating from any zero controls $W$ by $\|w_x\|_1$.
More locally, integrate $(\sqrt{|w|})'$ from the nearer endpoint
of the arc, starting at the edge of its strip when necessary.
The starting value is $O(\sqrt{k_z})$ and the squared derivative
off the strips has integral at most $I/4$. Together with Taylor's
estimate inside, this gives $|w(x)|\la R\dist_\T(x,Z)$ everywhere.

In particular $\|w_x\|_2\la R$. In the Hilbert integral the part
within $R^{-4}$ of the evaluation point costs $O(R^{-1})$ by
subtracting the central value and using this $L^2$ bound. The
remainder costs $O(WL)$. For the difference in \eqref{B-mod}, put
$r=|x|$ and observe that
\[
 \int_{|b|\le4r}|w_x(z+b)|^2\dd b
 \la r+Rr I\la R^2r .
\]
Thus the local part $|b|\le4r$ of either transform costs $O(Rr)$
after subtraction at its own evaluation point. The integral of the
kernel alone on this interval is bounded since both endpoints
are at distances comparable to $r$ from the pole. Outside the
interval the difference kernel is $O(r/b^2)$ for $|b|\le\pi$.
Use $|w(z+b)|\la R|b|$ and integrate to obtain \eqref{B-mod}.
\end{proof}

\subsection{Shrinking intervals of labels}\label{B-intervals}

We can suppose that $R$ exceeds any fixed threshold depending on
the stage data, since otherwise \eqref{B-element} bounds $\sH$.
We hold $R$ fixed throughout the construction. At $z=X(s,z_0)$
with $z_0$ active, $J_z(s)=J(s,z_0)$ is nondecreasing, and
\begin{equation}\label{B-Jbound}
 J_z(s)\ge c Q(s)^2,\qquad 1\le Q(s)\le C R .
\end{equation}
Indeed $(\log Q)'\le Q/2+m^2/2$ by \eqref{B-ric} and $Q\ge1$.
Integration gives the first inequality with
$c=e^{-m^2\tau}/Q(0)^2$. The second follows by integrating the
Hilbert kernel at the zero using \eqref{B-mod} and $M\la R$.

For each active label start with radius $\ell_z=a/R$, where
$a>0$ is small enough that the neighborhoods of all initial zeros
of radius $64a/R$ are disjoint on the lift. Put
$d_z(s)=\ell_z(s)J_z(s)$. Keep the material radius fixed until
\begin{equation}\label{B-triggers}
 d_z=L^{-2}\quad\text{or}\quad
 \max_{|\xi|\le32\ell_z}\left|\log\frac{J(s,z_0+\xi)}{J_z(s)}\right|
 =\log 2 .
\end{equation}
Halve it then, repeating at the same time as needed until both
quantities are strictly below their thresholds. We use the values
after these changes. Positivity and uniform continuity of $J$ on
a compact regular time interval ensure only finitely many halvings.
By nesting, for the current radius $\ell_z(s)$ we have
\[
 \tfrac12\le\frac{J(v,z_0+\xi)}{J_z(v)}\le2
 \qquad (|\xi|\le32\ell_z(s),\ 0\le v\le s).
\]
At time $s$ the image reaches at least $16d_z(s)$ on either side
of the zero.

\begin{lemma}\label{B-transfer}
Suppose $0<h\le L^{-2}$, $h/J_z(s)\le a/R$ and every label
$\beta$ ending within $h$ of $z$ satisfies
\begin{equation}\label{B-good}
 \int_0^s |q(v,X(v,\beta))-q_z(v)|\dd v\le\log(5/4).
\end{equation}
Then $d_z(s)\ge h/200$.
\end{lemma}
\begin{proof}
The Jacobian ratio for these labels lies in $[4/5,5/4]$ throughout
the past. Integrating at time $s$ shows that the inverse image of
the specified interval contains $|\xi|\le h/(2J_z(s))$ about
$z_0$. A radius $\ell\le h/(100J_z(s))$ therefore satisfies both
tests strictly at every earlier time, since $J_z$ is nondecreasing.
The initial radius is at least $h/J_z(s)$, and the last halving
can take the radius no lower than $h/(200J_z(s))$.
\end{proof}

We first apply the lemma with
\begin{equation}\label{B-oldh}
 h_0=\frac{cQ(s)}{RL^2},\qquad d_z(s)\ge h_0/200 .
\end{equation}
For small fixed $c$ the size conditions follow from \eqref{B-Jbound}.
Follow a trajectory ending at distance $0<r_s\le h_0$ from $z$
on the lift. Denote its earlier distances by $r_v$, and put
$U_v=1+(s-v)Q(s)/2$. As long as $r_v\le 2r_s/U_v^2$ backwards
from $s$, \eqref{B-mod} bounds the integral of the maximum strain
difference from the zero along the segment by
\[
 CR\int_0^s \frac{r_s}{U_v^2}\log(eU_v^2/r_s)\dd v
 \le \frac{CRr_s}{Q(s)}\log(e/r_s)<\log(5/4).
\]
Here one integrates only over the times on which the assumed bound
holds, then extends its majorant to $[0,s]$. The last inequality
follows by taking $c$ small since $Q(s)\ge1$. The derivative of
$\log r_v$ is the mean strain on the segment. By \eqref{B-back}
we can therefore replace the factor two by
$(5/4)e^{m^2\tau^2/4}<2$. Continuity extends the estimate to
$v=0$, proving \eqref{B-good} and hence \eqref{B-oldh}.

\subsection{The auxiliary profile}\label{B-insert}

Let $\chi$ be smooth and even, one on $[-1,1]$, zero outside
$(-2,2)$ and strictly decreasing on $(1,2)$. Write $\ell=\ell_z(s)$,
$d=d_z(s)$, $x=X(s,z_0+\xi)$ and $J_\xi=J(s,z_0+\xi)$.
For $|\xi|\le32\ell$ at each active zero set
\begin{equation}\label{B-aux}
 v(s,x)=
 \begin{cases}
 w(s,x)+\sigma_z\,\xi J_\xi\,\chi(\xi/\ell),&\sigma_z\ne0,\\
 w(s,x)(1-\chi(\xi/(4\ell)))+\xi J_\xi\,\chi(\xi/\ell),&\sigma_z=0 .
 \end{cases}
\end{equation}
Elsewhere take $v=w$. Between halvings $v/J_\xi$ is fixed on
each trajectory, so $D_tv=qv$. At a crossing the inserted term
reinforces each sign. At a contact it creates an upward crossing
separated from the original profile by the gaps
$2\ell\le|\xi|\le4\ell$. This choice leaves the direct downward
crossings precisely at $Z_-$, with slope magnitudes
$\gam_z=s_z+\mathbf1_{\{z\in\Act\}}$ independent of all halvings.

Since $|x-z|\asymp J_z|\xi|$ in these neighborhoods, Taylor
expansion of the initial profile gives
\begin{align}
 |w(x)|+|v(x)|&\le C|x-z| && (|\xi|\le32\ell),\label{B-upper}\\
 |w(x)|&\le C\ell |x-z| &&(\sigma_z=0,\ |\xi|\le8\ell),\label{B-removed}\\
 |v(x)|&\ge c|x-z| &&(|x-z|\le d/4).\label{B-lower}
\end{align}
For \eqref{B-removed} both $w_0$ and $w_0'$ vanish at $z_0$.
For \eqref{B-lower} we have $|\xi|\le\ell/2$, so the inserted
term has full strength. To the right its sign is $\sigma_z$ at
a crossing and positive at a contact. In particular
$\|e\|_\infty\la L^{-2}$, $|m_v|\la1$ and $|M-M_v|\la1$.

In fact $|v(x)|\la R\dist_\T(x,Z_v)$ with $Z_v=\{v=0\}$.
For distance to a true zero use \eqref{B-mod} for $w$.
An inserted term is bounded by a constant times its distance
to its own center, and also by a constant times its distance to
the exterior of the $32\ell$ neighborhood. For a zero $y$ in a
gap and $x$ in the same neighborhood, $v/J_\xi$ as a function
of the label is uniformly Lipschitz and vanishes at the label of
$y$. This gives $|v(x)|\la|x-y|$. For $x$ outside, on the lift
$|x-z|\le 2|x-y|$ since the gap ends by $8d$ and the neighborhood
reaches $16d$. This proves the assertion for every lifted zero.
There are at most $3K_Z$ sign intervals per period. For a positive
value at $x$ followed by a negative value at $x+r$, an endpoint
must lie between them. Both values are bounded by $CRr$, and
the possible $x$ have total length $O(r)$. Hence
\begin{equation}\label{B-smallpair}
 \int_\T p(x)n(x+r)\dd x\le CR^2r^3,\qquad 0<r\le1 .
\end{equation}

\subsection{Changes of radius and the velocity error}

At a halving, first shrink the linear term while leaving the
factor on $w$ unchanged. This can only decrease the two densities
$p,n$, and the subtraction in \eqref{B-pair} stays fixed.
At a contact we must then restore part of the true density on
$2\ell\le|\xi|\le8\ell$, with $\ell$ the old radius. This part
has a single sign and mass at most $C\ell d^2$ by \eqref{B-removed}.
It is separated from every opposite sign by at least $cd$,
since the surviving insertion ends at $|\xi|=\ell$ and the
true sign is the same on both sides out to $32\ell$. From a
restored point the opposite density at distance $r$ is at most
$CR(d+r)$ by the estimate from the true zero. Thus the cost per
unit mass, in the appropriate direction on the lift, is at most
\[
 C\int_{cd}^\infty R(d+r)r^{-4}\dd r\le CR/d^2 .
\]
We can perform simultaneous changes successively, since the
neighborhoods are disjoint. The sum of all positive jumps of
$\calE$ is bounded by
$C\sum_{z\in\Act}\sum_{j\ge0}R(a/R)2^{-j}\la1$.

Between changes the error $e=w-v$ satisfies
\begin{equation}\label{B-holder}
 [e]_{C^{1/2}}+[Q_e]_{C^{1/2}}\le CR,\qquad \|Q_e\|_\infty\le C .
\end{equation}
Two labels in the current $32\ell$ interval with present separation
$b$ in physical space have always been separated by at most $4b$.
This follows by integrating the Jacobian bounds and using the
monotonicity of $J_z$. Thus $\|q_x\|_2\la R$ from \eqref{B-element}
gives a difference at most $CR\sqrt b$ between their log Jacobians
by \eqref{B-flow}. Their Jacobians differ by at most $CRJ_z\sqrt b$.
Since $e/J_\xi$ is $O(\ell)$ and uniformly Lipschitz in the label,
the difference in $e$ is $O(b+dR\sqrt b)$. Each correction vanishes
at the boundary and can be extended by zero. The Hilbert transform
is bounded on $C^{1/2}$. Splitting its integral at $R^{-4}$ and
using $\|e\|_\infty\la L^{-2}$ gives
$\|Q_e\|_\infty\la R R^{-2}+L^{-2}L$, proving \eqref{B-holder}.

Fix $\epsilon=R^{-10}$ and write
\[
 E_>(s)=\int_\T p(x)\int_\epsilon^\infty
           n(x+r)r^{-4}\dd r\dd x .
\]
The bracket $[Q_e]_{x,x+r}$ is $O(R\sqrt r)$ up to $\epsilon$
and $O(1)$ thereafter. Hence \eqref{B-smallpair} gives
\begin{equation}\label{B-err}
 |\mathcal E_{\rm err}|\la R^3\sqrt\epsilon+E_>\la1+E_>.
\end{equation}

\subsection{The ordered integral and the positive strain}

\begin{lemma}\label{B-diss}
The auxiliary profile on $[0,t]$ satisfies
\begin{align}
 \int_0^t(1+\mathcal B+M^3)\dd s &\la R^{2/5}L^C,\label{B-sumd}\\
 \sup_{s\le t}M(s)&\la R^{1/5}L^C,\qquad
 \sup_{s\le t}\log\sH(s)\la R^{17/30}L^C.\label{B-sumM}
\end{align}
Also $\sup_{s\le t}E_>(s)\la R^{2/5}L^C$.
\end{lemma}
\begin{proof}
We first estimate $\calE$ from below at a time $s$, keeping the
contribution near each downward crossing, active or inactive.
For such a crossing let
\[
 J_*=\mathcal L_z(s)=\max_{0\le v'\le s}J_z(v'),\qquad
 \lambda=c\epsilon/J_*,\qquad \rho_z=\lambda J_z(s)/2 .
\]
For $|\xi|\le\lambda$ and $0\le v'\le s$,
\[
 \frac{J(v',z_0+\xi)}{J_z(v')}=1+O\left(\sqrt{|\xi|/\lambda}\right).
\]
Indeed, as long as all these ratios lie between $1/2$ and $2$,
the distance to the zero is at most $2J_*|\xi|$. By \eqref{B-mod}
the integrated strain difference is at most
$CTR\sqrt{J_*|\xi|}$. Since $R\sqrt{J_*\lambda}=\sqrt c\,R^{-4}$,
this keeps the ratios strictly within the assumed range and gives
the stated estimate.

The label intervals so obtained are disjoint. At active crossings
$J_*=J_z(s)$ and $c\epsilon<d_z(s)$ by \eqref{B-oldh}, so the
interval is contained in the region where the linear term has
full strength. At inactive crossings the intervals avoid all
insertions by the initial spacing. The label function $v/J_\xi$
is thus $-\gam_z\xi+O(\xi^2)$. Integrating the estimate on $J$
gives $x=X(s,z_0+\xi)-z=J_z(s)\xi(1+O(\sqrt{|\xi|/\lambda}))$.
In physical coordinates this proves the absolute bound
\[
 |v(s,z+x)+\gam_z x|\le C|x|\sqrt{|x|/\rho_z},
 \qquad |x|\le\rho_z .
\]
It is important here that the remainder is independent of any
lower bound on $\gam_z$.

For $0<r<\rho_z$, pairs straddling this crossing contribute
$\gam_z^2 r^3/6+O(r^3\sqrt{r/\rho_z})$ to the integral in
\eqref{B-smallpair}. After subtraction their contribution to
$\calE$ is $\gam_z^2\log\rho_z/6+O(1)$. Since
$\rho_z\le\epsilon$, we can keep these disjoint regions and all
separations above $\epsilon$, dropping only nonnegative terms.
Using $\log J_z(s)=\int_0^s q_z(v')\dd v'$ yields
\[
 \calE(s)\ge E_>(s)
 +\sum_{z\in Z_-}\frac{\gam_z^2}{6}
   \left(\int_0^s q_z(v')\dd v'-\log\mathcal L_z(s)\right)-C(1+L).
\]
At $s=0$ every pair with separation below $c\epsilon/2$ straddles
one of these crossings, since the gaps have length comparable to
$a/R$ and the original zeros have fixed spacing. The initial
profile $v$ is uniformly Lipschitz. Thus the integral in
\eqref{B-smallpair} is initially $O(r^3)$ up to radius one.
Integrating above $c\epsilon/2$ and using the finite part below
it gives $\calE(0)\la 1+L$.

The signed integrals of $q_z$ cancel exactly against the flux
in Lemma~\ref{B-ordered}. What remains from the small separations
is bounded by $\log\mathcal L_z(s)\le\int_0^s q_z^+(v')\dd v'$,
with $q_z^+\le2$ at inactive labels. Including the jumps and
\eqref{B-err}, we obtain
\[
 E_>(s)+\frac2\pi\int_0^s\mathcal B\dd v'
 \la 1+L+\sum_{z\in\Act}\int_0^s Q_z\dd v'+\int_0^s E_>\dd v',
 \qquad Q_z=q_z\quad(z\in\Act).
\]
The part of $E_>$ with $2\pi\le r\le4\pi$ controls $m_+m_-$,
so $M^2\la1+E_>$ by the bounds on $m_v$ and $M-M_v$.
Also $M^3\la1+\mathcal B$ by Lemma~\ref{B-ordered}. Gronwall
therefore gives
\begin{equation}\label{B-Dq}
 \sup_{0\le s\le t}(E_>(s)+M(s)^2)+\int_0^t(\mathcal B+M^3)\dd s
 \la 1+L+\sum_{z\in\Act}\int_0^t Q_z\dd s .
\end{equation}

It remains to control the right side by the dissipation on the
left. At an active zero $z$ the signs that contribute positively
to the strain have mass
\[
 m_z(l)=\int_{z-l}^z w_+(x)\dd x+\int_z^{z+l}(-w(x))_+\dd x .
\]
We claim that, for $d/8\le l\le2$,
\begin{equation}\label{B-tube}
 m_z(l)\le CL\,l^{5/2}\sqrt{\mathcal B}/d+C\ell d^2
       +C\sum_{j\ne z}m_{{\rm lost},j}(l),
\end{equation}
where the sum is over other active contacts. Here
$m_{{\rm lost},j}(l)$ is the integral on $[z-l,z+l]$ of $|w|$
times $\chi(\xi/(4\ell_j))$ in the label coordinates at $j$,
extended by zero outside that neighborhood.

First estimate $N=\int_z^{z+l} n$ for the auxiliary profile.
Take a strip of positive density at distances $[d/64,d/32]$
from $z$, to the left for a downward crossing and to the right
otherwise. In the latter case the negative density on the right
starts beyond $d/4$. Thus every $x$ in the strip precedes all
the mass counted in $N$, and \eqref{B-lower} gives strip mass
at least $cd^2$. For each such $x$ we have
\[
 G_x(\log r)=0\quad (r<d/128),\qquad
 G_x(\log r)\ge\frac{N}{(4l)^{5/2}}\quad(2l\le r\le4l).
\]
Compare averages on adjacent intervals of log length $\log 2$,
starting at $[2l,4l]$ in the radius and halving until the whole
interval lies below $d/128$. Each difference is at most
$C\sqrt{\D(G_x)}$ by Cauchy--Schwarz and the positive lower
bound on the kernel for these separations. There are $O(L)$
steps by \eqref{B-oldh}. Squaring and integrating against $p(x)$
on the strip gives $d^2N^2\la L^2l^5\mathcal B$. Reflection and
negation give the same estimate for $\int_{z-l}^z p$ using $F_y$.

The true mass of either sign can exceed the corresponding
auxiliary mass only where a contact correction removes it.
At $z$ this loss is $O(\ell d^2)$ by \eqref{B-removed}, proving
\eqref{B-tube}. At another contact $j$ the removed density is
supported in $|\xi|\le8\ell_j$, at physical distance at least
$12d_j$ from the complement of its $32\ell_j$ neighborhood.
If this support meets the tested interval then $l\ge12d_j$,
since $z$ is outside the neighborhood. Thus the loss is at most
$C\ell_j d_j^2\le Cl^2/R$. The local term satisfies the same
bound since $d\le8l$. We have proved
\begin{equation}\label{B-tube2}
 m_z(l)\le CL\,l^{5/2}\sqrt{\mathcal B}/d+Cl^2/R,
 \qquad d/8\le l\le2 .
\end{equation}

Now suppose $Q$ exceeds a sufficiently large constant times $M$.
In the Hilbert integral at $z$, distances below $c_1 Q/R$ and
above $C_1 M/Q$ together cost at most $Q/3$ in absolute value
by \eqref{B-mod} and the mass bound, for small $c_1$ and large
$C_1$. The region inside $d/8$ costs $O(d)$ by \eqref{B-upper}
and can also be discarded. On the remaining $O(L)$ dyadic annuli
the kernel favors positive values to the left and negative values
to the right. On an annulus of outer radius $r$ its magnitude is
at most $C/r$. Thus some $d/8\le r\le2C_1M/Q\le1$ satisfies
$m_z(r)\gtrsim Qr/L$. For large $R$ the term $Cr^2/R$ in
\eqref{B-tube2} is smaller than half this lower bound. Using
\eqref{B-oldh} we obtain
\[
 \mathcal B\gtrsim\frac{d^2Q^2}{r^3L^4}
 \gtrsim\frac{Q^7}{R^2M^3L^8}.
\]
Consequently every zero, including the inactive ones, satisfies
\[
 q_z^+\la M+R^{2/7}L^C M^{3/7}\mathcal B^{1/7}.
\]
Put $S=1+\int_0^t(\mathcal B+M^3)\dd s$. By H\"older the two
terms on the right have integrals bounded by $CS^{1/3}$ and
$CR^{2/7}L^C S^{2/7}$, respectively. Equation \eqref{B-Dq}
therefore gives
\[
 S\la 1+L+S^{1/3}+R^{2/7}L^C S^{2/7}.
\]
Absorption gives $S\la R^{2/5}L^C$ and also, summing over labels,
\begin{equation}\label{B-downq}
 \sum_{z\in Z}\int_0^t q_z^+\dd s\la R^{2/5}L^C .
\end{equation}
This proves \eqref{B-sumd}. Substitution in \eqref{B-Dq} bounds
$E_>$ and $M^2$ by the same quantity.

For the last bound in \eqref{B-sumM}, differentiate the vorticity
equation three times to get
\[
 D_t w'''=wHw'''+2w'Hw''-2qw''' .
\]
Integration by parts gives
$\|w'\|_6^2\le5W\|w''\|_3$ and
$\|w''\|_3^2\le2\|w'\|_6\|w'''\|_2$.
It follows from the $L^3$ bound for $H$ that
$\|w'Hw''\|_2\la W\|w'''\|_2$.
Taking the $L^2$ energies of $w'''$ and $w$ gives
$|(\log\sH)'|\la W+\|q\|_\infty$. Hence by \eqref{B-element},
\[
 \sup_{s\le t}\log\sH(s)
 \la 1+L\left(1+\sqrt R\int_0^t M^{1/2}\dd s\right)
 \la 1+L(1+\sqrt R\,S^{1/6})\la R^{17/30}L^C .
\]
\end{proof}

For a stage with bounded $W$ we can instead split the Hilbert
integral at $\sH^{-2}$. Using $\|w_x\|_\infty\la\sH$ inside
gives $\|q\|_\infty\la1+W\log\sH$. The preceding differential
inequality for $\log\sH$ and Gronwall now bound $\sH$ on that
stage, as needed for Lemma~\ref{B-omit}.

\section{Fisher information and signed moments}\label{sec:B5}

The derivative of the Fisher integral couples the two sides of each
sign change. In the derivative of a signed moment at the same zero,
a similar mixed term is accompanied by two nonnegative quadratic
forms, one on each side~\cite{Chen,S3}. We choose the coefficient
of the moment to cancel the mixed term at zero frequency in the
logarithm of distance. We shall need the resulting inequality even
at a contact, where the two sides have the same sign.

At a material zero $b$ define
\[
 B_b=\lim_{\eta\downarrow0}\left(
 \int_{|x|>\eta}\frac{\sg(x)w(b+x)}{x^2}\dd x
 -2w_x(b)\log(1/\eta)\right).
\]
The integral uses the full periodic lift. In particular the slope in
the subtraction carries its sign. For any material zero $z$ put
\begin{align*}
 I_z&=-\frac8\pi\int_0^\infty\!\!\int_0^\infty
 \frac{w(z+r)w(z-s)}{(r+s)^3}\dd r\dd s,\\
 J_z^{\rm m}&=2\int_\R\frac{\sg(x)w(z+x)}{x^2}
 \left(q(z+x)-\frac{u(z+x)-u(z)}x\right)\dd x .
\end{align*}
The superscript distinguishes $J_z^{\rm m}$ from the flow Jacobian.
Both integrals converge absolutely. In the second, the expression in
parentheses is $O(|x|)$ at the origin.

\begin{lemma}\label{B-fisher}\label{A-fisher}
For a smooth solution,
\[
 \F'=2\sum_{z\in Z}s_z q_z+\sum_{z\in Z}\sigma_z I_z,\qquad
 B_b'=2w_x(b)q_b+J_b^{\rm m}.
\]
Define $F,G$ at $z$ by
\[
 F(\log r)=r^{-3/2}\int_0^r w(z+s)\dd s,\qquad
 G(\log r)=-r^{-3/2}\int_0^r w(z-s)\dd s.
\]
Then $D_z=\D(F)+\D(G)$ satisfies
\begin{equation}\label{B-strict}
 I_z-\tfrac34J_z^{\rm m}\le -c_0D_z,\qquad
 c_0=\frac1\pi\left(\frac34-\frac7{4\pi}\right)>0 .
\end{equation}
\end{lemma}

\begin{proof}
On each sign arc, \eqref{B-flow} gives the balance law
\[
 \partial_t\left(\frac{w_x^2}{|w|}\right)
 +\partial_x\left(u\frac{w_x^2}{|w|}\right)
 =2\sg(w)w_x H w_x .
\]
Delete distance $\eta$ on either side of each moving zero $z$.
At the right edge of the deleted interval the relative velocity is
$u(z+\eta)-u(z)=q_z\eta+O(\eta^2)$. At the left edge the linear
term and the boundary orientation both change sign. Thus a
simple zero contributes $s_zq_z$ on each side. At a degenerate zero
the density stays locally bounded by the argument of
Lemma~\ref{B-budget}, so its flux tends to zero. The slopes in the
subtractions are constant by \eqref{B-flow}. On any compact interval
of smooth existence the local estimates are uniform in time, and one
may pass to the limit in the time-integrated balance law.

Write $k_{\T}(v)=(2\pi)^{-1}\cot(v/2)$. Skew symmetry of $k_{\T}$ replaces the
factor $2\sg(w(x))$ in the integrated source by
$\sg(w(x))-\sg(w(y))$. Only rectangles of opposite signs remain.
Integrating by parts once in each variable gives
\[
 -\iint_{\T^2}(\sg(w(x))-\sg(w(y)))\,
       k_{\T}''(x-y)w(x)w(y)\dd x\dd y .
\]
At a common corner of two arcs we have $|w(x)w(y)|\la_t rs$
in terms of the two distances $r,s$ to the corner. The resulting
singularity $rs/(r+s)^3$ is integrable. Equivalently one can first
cut off $r+s<\eta$ smoothly, with an error $O_t(\eta)$ from
derivatives of the cutoff.

Use $k_{\T}''(v)=(2/\pi)\sum_{j\in\mathbb Z}(v+2\pi j)^{-3}$ and
unfold, keeping the left point $y$ modulo the period and doubling
the integral on $x>y$. On this lift,
\[
 \sg(w(x))-\sg(w(y))=2\sum_{y<z<x}\sigma_z .
\]
For a fixed zero modulo the period, summing over its lifts and
translating both endpoints gives $r=x-z>0$, $s=z-y>0$ without
restriction. The result is $\sum_z\sigma_z I_z$. The multiplicity
at separation $d\ge1$ is $O(1+d)$, which is summable against
$d^{-3}\dd d$.

For the moment take $a(x)=u(b+x)-u(b)$ and
$\rho(x)=\sg(x)w(b+x)/x^2$. In coordinates moving with $b$,
\[
 \partial_t\rho+\partial_x(a\rho)=2(q(b+x)-a(x)/x)\rho .
\]
The two inner edges give
$a(\eta)\rho(\eta)-a(-\eta)\rho(-\eta)\to2w_x(b)q_b$.
The flux at infinity vanishes. This proves the second balance law.

\smallskip
\noindent\emph{The two quadratic forms.}
Let $\partial$ denote differentiation in the logarithmic variable,
and put
\[
 k_0(x)=(2\cosh(x/2))^{-3},\qquad
 4k_3(x)=\operatorname{sech}(x/2)+\operatorname{sech}^3(x/2).
\]
We derive the identities of \cite[Section 3]{S3} in the form
\begin{align*}
 \pi I_z&=8\langle(\partial+3/2)F,k_0*(\partial+3/2)G\rangle,\\
 \pi J_z^{\rm m}&=\D(F)+\D(G)+4\langle F,k_3*G\rangle ,
\end{align*}
where the inner products are on $\R$. The first follows on writing
$w(z+r)=\sqrt r\,(\partial+3/2)F(\log r)$ and
$-w(z-s)=\sqrt s\,(\partial+3/2)G(\log s)$.

For the second, replace $w(z+\cdot)$ by a compactly supported smooth
function $a$ on the line with $a(0)=0$, and use the line Hilbert
transform. Put $a_+(r)=a(r)$ and $a_-(s)=-a(-s)$.
The contribution of each ray to itself is \eqref{B-oneside}
with the sign of the source reversed, reflecting the negative ray
as well. For the contribution of the negative ray to the positive
ray, the velocity difference quotient averages the kernel
$1/(x+s)$ over $0<x<r$. Hence the kernel on $a_+(r)a_-(s)$ in
$\pi J_z^{\rm m}$ is $2(K(r,s)+K(s,r))$, where
\[
 K(r,s)=r^{-3}\left(\log(1+r/s)-\frac r{r+s}\right),\qquad
 K_{rs}(r,s)=\frac{3r+s}{r^2s(r+s)^3}.
\]
Since $K$ tends to zero as either argument tends to infinity with
the other fixed, it is the integral of
$K_{rs}$ on $[r,\infty)\times[s,\infty)$. Interchanging integrals
therefore replaces each density by its primitive. The interchange
is justified by $0\le K(r,s)\le 1/(2rs^2)$ when $r\le s$
and $K(r,s)\le r^{-3}\log(1+r/s)$ when $s\le r$, since both
densities vanish at least linearly at zero. In logarithmic
coordinates the resulting kernel is
\[
 2(rs)^{5/2}\big(K_{rs}(r,s)+K_{rs}(s,r)\big)
 =4k_3(\log r-\log s).
\]

To pass to the periodic lift, multiply $w(z+x)$ by $\chi_0(x/N)$,
where $\chi_0$ is smooth, equals one on $[-1,1]$ and vanishes
outside $[-2,2]$. The profiles and their log derivatives are
$O_t(r^{1/2})$ at zero and $O_t(r^{-1/2})$ at infinity, uniformly
in $N\ge1$. This gives convergence in $H^1(\R)$ and hence in the
form $\D$. For the left side of the second identity write the
bracket as
\[
 \int_0^1\big(q(z+x)-q(z+\theta x)\big)\dd\theta .
\]
By the partial fractions of the cotangent the transform difference
is the principal value on the line against the difference of the two Hilbert
kernels. For $|x|\le N/2$ the discarded part of that kernel is
$O(|x|/y^2)$ at $|y|\ge N$. The bracket error is $O_t(|x|/N)$,
so its integral against $|w(z+x)|/x^2$ costs
$O_t((1+\log N)/N)$. Outside $|x|\le N/2$ the same integrated
bound follows from the uniform $O_t(1+\log N)$ bound for the
truncated transform, obtained by local Lipschitz subtraction
and integration of the kernel out to the support scale.
This argument also applies to nonzero mean.

\smallskip
\noindent\emph{The choice of coefficient.}
Use $\widehat v(\xi)=\int_\R e^{-i\xi x}v(x)\dd x$ with Fourier
measure $\dd\xi/(2\pi)$. The transforms of
$\operatorname{sech}(x/2)$ and $\operatorname{sech}^3(x/2)$ are
$2\pi\operatorname{sech}(\pi\xi)$ and
$\pi(1+4\xi^2)\operatorname{sech}(\pi\xi)$, respectively, by the
beta integral with variable $e^x$. The multiplier of $\D$ is
\[
 d(\xi)=2\int_\R (1-\cos(\xi x))
       \frac{\cosh(x/2)}{4\sinh^2(x/2)}\dd x
 =\xi\int_\R\frac{\sin(\xi x)}{\sinh(x/2)}\dd x
 =2\pi\xi\tanh(\pi\xi).
\]
For the last equality expand $1/\sinh(x/2)$ on $x>0$ in odd
powers of $e^{-x/2}$ and use the partial fractions of $\tanh$.
The mixed multiplier of $\pi(I_z-\tfrac34J_z^{\rm m})$ is
\[
 \pi\operatorname{sech}(\pi\xi)
 \left[(\xi^2+\tfrac94)(1+4\xi^2)-\tfrac34(3+4\xi^2)\right]
 =\pi(4\xi^4+7\xi^2)\operatorname{sech}(\pi\xi).
\]
The constant term has disappeared. This multiplier is at most
$2\kappa d(\xi)$, with $\kappa=7/(4\pi)$, since
$7+4\xi^2\le 7\sinh(\pi\xi)/(\pi\xi)$ by the power series.
Thus the mixed integral is bounded in absolute value by
$\kappa(\D(F)+\D(G))$. The two diagonal terms have coefficient
$-3/4$, which proves \eqref{B-strict} even when the profiles
change sign.
\end{proof}

\section{Distortion at the active zeros}\label{sec:B6}\label{B-improve}

The comparison \eqref{B-strict} has the right sign at an upward
crossing. At a downward crossing the Fisher derivative contains
$-I_z$, whose positive part comes from pairs of the same sign on
opposite sides of $z$. Such pairs also occur if we use a moment at
a contact. We shall estimate all these pairs together.

Fix a test time $t$ in the stage. Throughout $[0,t]$ use $R=R(t)$,
$L=\log(eR)$ and the auxiliary function of Section~\ref{sec:B4}
for this fixed $R$. We may take $R$ larger than a constant determined
by the stage data. Write
\[
 V=1+\sum_{b\in\Centers}D_b,\qquad D=1+\mathcal B,\qquad
 \mathcal A=\frac8\pi\sum_{z\in\Act}\int_0^\infty\!\!\int_0^\infty
 \frac{[w(z+r)w(z-v)]_+}{(r+v)^3}\dd r\dd v .
\]
Here $V$ measures the logarithmic profiles of $w$ and $D$ those
of the auxiliary function in \eqref{B-pair}. The estimate for
$\mathcal A$ will be used twice. With the radius $h_0$ of
\eqref{B-oldh} it gives a first bound on $\int_0^t V$. This bound
will allow us to increase the radius when the recent values of $V$
are small enough, and thereby obtain a bound for $\int_0^t\mathcal A$
of order strictly less than $R$.

\subsection{Two bounds for the mass near a zero}

For every $b\in\Centers$ we have
\begin{equation}\label{B-upprimitive}
 \left|\int_0^y w(b\pm v)\dd v\right|
 \le\int_0^y|w(b\pm v)|\dd v
 \la L\sqrt V\,y^{3/2},\qquad 0<y\le8\pi .
\end{equation}
First estimate the signed integral. For either profile $\Phi=F,G$
of Lemma~\ref{B-fisher}, \eqref{B-mod} and \eqref{B-element} give
\[
 |\Phi(\log r)|+|\Phi'(\log r)|\la R\sqrt r
 \qquad(0<r\le 16\pi).
\]
In particular $\Phi$ is bounded up to $r=R^{-4}$ and on the unit
logarithmic interval centered at $-4\log R$. For $y>R^{-4}$ move
this interval to $\log y$ in $O(L)$ steps of length at most one.
Two successive averages differ by at most $C\sqrt{\D(\Phi)}$ by
Cauchy--Schwarz, since the kernel of $\D$ is bounded below for
separations at most two. Now halve the interval about $\log y$
until its length is at most $R^{-2}$. At length $a\le1$ the kernel
is bounded below by $c/a^2$ on the interval squared, so each
halving has the same cost. The final average differs from the
point value by $O(R^{-1})$ by the derivative bound. This proves the
signed estimate. Taking differences at the endpoints of the at most
$4K_Z+1$ sign pieces gives the absolute estimate. In particular
$M\la L\sqrt V$.

At an active zero $z$, write $Q=q_z$, $P=P_z$ and $\Pi=1+P$.
The pressure gives a second mass bound. Its time integrals obey
\begin{equation}\label{B-qpressure}
 \int_0^t Q^{7/2}\dd s\la R^{7/5}L^C,\qquad
 \int_0^t P\dd s\la R^{4/5}L^C,\qquad
 \int_0^t \frac{P}{Q^2}\dd s\la 1 .
\end{equation}
Indeed the pointwise estimate for $q_z^+$ in the proof of
Lemma~\ref{B-diss} gives
\[
 \int_0^t Q^{7/2}\dd s
 \la (\sup M)^{1/2}\int_0^t M^3\dd s
 + R L^C\left(\int_0^t M^3\dd s\int_0^t\mathcal B\dd s\right)^{1/2}.
\]
Apply \eqref{B-sumd} and \eqref{B-sumM}. Then
$\int_0^t Q^2\dd s\la R^{4/5}L^C$ by H\"older. For the two
pressure integrals use
\[
 P=\tfrac12(Q^2+m^2)-Q',\qquad
 P/Q^2=(1/Q)'+\tfrac12+m^2/(2Q^2)
\]
with $Q\ge1$ and $Q(0)$ bounded by the stage data.

At each time, the trace \eqref{B-trace} gives
\begin{equation}\label{B-pmass}
 \int_{z-l}^{z+l}|w|\la L^C l\sqrt{\Pi},\qquad 0<l\le1 .
\end{equation}
In fact $f_x=H^2w=m-w$, so the imaginary part of the trace is
\[
 G(x)=\frac{f(z+x)-f(z)}{x}
     =m-\frac1x\int_0^x w(z+y)\dd y .
\]
Since $|w(z+y)|\la R|y|$ for $|y|\le2$, we have $|G'|\la R$
there, including at the removable singularity. At every $|x|\le1$
replace $G(x)$ by its average on a centered interval of length
$R^{-2}$. This costs $O(R^{-1})$ and the average is
$O(\sqrt{L P})$ by the Fourier bound following \eqref{B-trace}.
Thus $f(z+x)-mx$ oscillates by at most $Cl(1+\sqrt{L P})$ for
$|x|\le l$. Its derivative is $-w(z+x)$, so its variation is at
most $K_Z+1$ times that oscillation. This proves \eqref{B-pmass}.

\subsection{Same-sign pairs at a fixed scale}

For each active zero the part of $\mathcal A$ with $\max(r,v)>1$
costs $O(M^2)$. Indeed the translates of a period square with
indices $j,k\ge0$ contribute at most $CM^2(1+j+k)^{-3}$ each
in this region. For the rest take dyadic squares with the inner
square removed,
\[
 l/2<\max(r,v)\le l,\qquad l=1,1/2,1/4,\ldots .
\]
When $l<d_z/8$, the upper bound \eqref{B-upper} gives a contribution
$O(l)$ even at a contact. When $l\ge d_z/8$, both masses are at
most $CL^C l\sqrt\Pi$ by \eqref{B-pmass}. There is another bound
for one of the two masses. For negative pairs use \eqref{B-tube2}
on the right, and for positive pairs use it on the left. Its
$Cl^2/R$ error, multiplied by $CRl^2$ for the opposite mass
from \eqref{B-mod} and divided by $l^3$, costs $Cl$. Consequently,
for any $h>0$ with $d_z\ge h/200$, the contribution at this
scale is bounded by
\begin{equation}\label{B-minshell}
 Cl+CL^C\min\left\{\frac{\Pi}{l},
                 \frac{\sqrt{\Pi D}\sqrt l}{h}\right\}.
\end{equation}
Only scales $l\ge c/(R L^2)$ need the minimum by \eqref{B-oldh}
and $Q\ge1$. Thus a single list of $O(L)$ scales suffices for the
whole time interval.

First use $h=h_0=cQ/(R L^2)$. The time integral of the minimum
is bounded by
\[
 \min\left\{\frac1l\int_0^t\Pi\dd s,\,
 C R L^2\sqrt l
 \left(\int_0^t\frac{\Pi}{Q^2}\dd s\int_0^t D\dd s\right)^{1/2}
 \right\}
 \la L^C\min\{R^{4/5}/l,R^{6/5}\sqrt l\}
\]
by \eqref{B-qpressure} and \eqref{B-sumd}. The two powers agree
at $l=R^{-4/15}$, where their common value is $R^{16/15}$.
Summing the scales and using $\int_0^t M^2\dd s\la R^{4/15}L^C$
for the tail gives
\[
 \int_0^t\mathcal A\dd s\la R^{16/15}L^C .
\]

\subsection{The size and derivative of the signed correction}

We need two versions of Hardy's inequality. One will be used in
Section~\ref{sec:B7}, where the coefficient of the Fisher integral
matters. The other controls terms involving omitted arcs by the
instantaneous $Y$ in \eqref{B-running}.

Measure distance $x$ into a sign arc of length $\lambda$ from an
endpoint $z$ towards its other endpoint $z'$. Write $g(x)=|w|$
in this coordinate and recall $k_z=\sH^{-4}\min(1,s_z)$.
On $[k_z,\lambda-k_{z'}]$ put
$I=\int g(x)x^{-2}\dd x$ and $E=\int (g')^2/g\dd x$.
Integration by parts gives
\[
 I=\left[-g(x)/x\right]_{k_z}^{\lambda-k_{z'}}
   +\int_{k_z}^{\lambda-k_{z'}}g'(x)x^{-1}\dd x
 \le C+\sqrt{IE}\le C+\tfrac12(I+E).
\]
At the initial endpoint $g(k_z)/k_z$ is bounded by Taylor's
formula, with limiting value zero if $k_z=0$. Thus $I\le E+C$.
The far strip costs $O(1)$ since $g(x)\la\lambda-x$ there and
$\lambda\ge4k_{z'}$. At a simple initial endpoint the finite
part on the near strip equals
$s_z\log k_z+O(\sH k_z)$. These errors are uniform even as a
simple slope tends to zero, by the bound on
$\sum_{s_z>0}s_z|\log k_z|$ in Lemma~\ref{B-budget}.

For the second version take any zero $b$ and set
\[
 N_b=\int_{k_b<|x|<\pi}\frac{|w(b+x)|}{x^2}\dd x .
\]
Integrate by parts on the two halves. The outer boundary terms
are nonpositive. In the resulting integral of $|w_x|/|x|$, each
strip about another simple zero $z$ contributes $O(1)$ because
$|x|\ge3k_z$ and $|w_x|$ is bounded there. Off all the strips
Cauchy--Schwarz gives
\[
 N_b\le C+\sqrt{N_b\big(\F+C(1+\log\sH)\big)} .
\]
As above this implies $N_b\le\F+C(1+\log\sH)$. The integral
beyond $\pi$ costs $CM$ by periodicity. Including the signed
finite part on the near strip gives
\begin{equation}\label{B-hardy}
 |B_b|\le\F+C(1+\log\sH+M),\qquad
 \int_{|x|>k_b}\frac{|w(b+x)|}{x^2}\dd x\la Y .
\end{equation}

In $I_z$ of Lemma~\ref{B-fisher} the absolute contribution of
pairs with an omitted endpoint is $O(Y)$. Suppose, for instance,
that the left endpoint $z-v$ is omitted. Its density is bounded
by Lemma~\ref{B-omit}. For $r\ge k_z$ integrate in $v$ first,
using $\int_0^\infty(r+v)^{-3}\dd v=1/(2r^2)$, and apply
\eqref{B-hardy}. For $0<r<k_z$ we have a simple zero. Use the
linear bound on the strip and the omitted density bound outside it.
The remaining integrals are bounded by a constant times
\[
 \int_0^{k_z}\!\!\int_0^{k_z}\frac{rv}{(r+v)^3}\dd v\dd r
 +\int_0^{k_z}r\dd r\int_{k_z}^\infty v^{-3}\dd v
 \la k_z+1 .
\]

Now put $U=\sum_{b\in\Centers}B_b$, and let $\alpha_z$ be the
orientation of a retained crossing, zero at all other zeros.
We can replace $\sum_z\sigma_z I_z$ in $\F'$ by
$\sum_z\alpha_z I_z$ at cost $O(Y)$. Indeed on unfolding both
sums, the coefficients agree for any two principal points by the
selection in Section~\ref{sec:B2}. The other pairs have just
been estimated. For $z\in\Centers$, \eqref{B-strict} gives
\[
 \alpha_z I_z-\tfrac34 J_z^{\rm m}
 \le -c_0 D_z+(\alpha_z-1)I_z .
\]
The last coefficient is nonpositive and vanishes at every
inactive center. Outside $\Centers$ only retained downward
crossings contribute, each with $-I_z$. For an upper bound we
therefore need only same-sign pairs. At an active zero these are
counted directly by $\mathcal A$. Across an inactive retained
crossing, principal points of equal sign belong to different
retained intervals, hence have an active zero between them.
For separations below one the multiplicity is at most $C K_Z$
on the lift. The longer pairs cost $CM^2$ by the period sum.
The boundary terms in Lemma~\ref{B-fisher} use only the fixed
slopes, so altogether
\begin{equation}\label{B-dissf}
 (\F-\tfrac34 U)' + c_0(V-1)
 \la \mathcal A+\|q\|_\infty+Y+M^2 .
\end{equation}
By \eqref{B-element} and \eqref{B-sumd},
\[
 \int_0^t\|q\|_\infty\dd s
 \la L\left(1+R^{1/2}\left(\int_0^t M^3\dd s\right)^{1/6}\right)
 \la R^{17/30}L^C .
\]
The full moments may count the same arc several times. For now we
need only $|\F-\tfrac34 U|\la R$, which follows from
\eqref{B-hardy} and Lemma~\ref{B-budget}. Integrating
\eqref{B-dissf} and using the first estimate for $\mathcal A$ gives
\begin{equation}\label{B-rough}
 \int_0^t V\dd s\la R^{16/15}L^C .
\end{equation}

\subsection{A strain estimate and a larger radius}

The estimate \eqref{B-upprimitive} controls the variation of the
strain on a short segment from an active zero. More precisely,
for $r=|x|$ with $0<r\le1/8$ we have
\begin{equation}\label{B-upmod}
 |q(z+x)-Q|
 \la L^C\left(\sqrt{rV}+R^{1/2}V^{1/4}r^{3/4}+R^{-1}\right).
\end{equation}
For $r<R^{-4}$ use \eqref{B-mod}. Otherwise the mass in
$|y-z|\le3r$ is at most $CL\sqrt V\,r^{3/2}$ by
\eqref{B-upprimitive}. Integrate $|w_x|$ from $z$, using
Cauchy--Schwarz against the Fisher density off the deleted
strips and the bounded derivative on the strips. This gives
\[
 \sup_{|y-z|\le3r}|w(y)|
 \la L^{1/2}R^{1/2}V^{1/4}r^{3/4}+r .
\]
For either Hilbert transform on this region, delete a symmetric
interval of radius $R^{-6}$ about its pole. The remaining kernel
has $L^1$ norm $O(L)$, and subtraction at the pole costs
$O(R^{-3}\|w_x\|_2)=O(R^{-2})$ on the deleted interval.
At distances $l\le |y-z|\le 2l$ with $l\ge3r$, up to distance
one, the difference kernel is $O(r/l^2)$. The dyadic sum of
$CLr\sqrt{V/l}$ is $O(L\sqrt{rV})$. Farther away the cost is
$O(Mr)$, bounded by the same quantity. This proves \eqref{B-upmod}.

Fix one active label and extend $V$ by zero off $[0,t]$. At
time $s$ define
\[
 V_*(s)=1+\sup_{\ell\ge1/Q(s)}
              \frac1\ell\int_{s-\ell}^s V(v)\dd v .
\]
The lower limit on the averaging length is important. By
\eqref{B-back}, the natural backward time scale for the
linearized flow at the zero is $1/Q(s)$. We shall see that
averages on shorter intervals are unnecessary.
With $Q=Q(s)$ put
\begin{equation}\label{B-upnew}
 h_1=cL^{-K}\min\left\{1,\frac{Q^2}{V_*},
       \frac{Q^{4/3}}{R^{2/3}V_*^{1/3}},\frac{Q^2}{R^{6/5}}\right\},
 \qquad h=\max(h_0,h_1).
\end{equation}
Here $K$ is a sufficiently large fixed exponent and $c>0$ a
sufficiently small constant. We claim that $d_z(s)\ge h/200$ for
the same auxiliary function as before. The first term ensures
$h_1\le L^{-2}$, and the last gives $h_1/J_z(s)\le a/R$ by
\eqref{B-Jbound}. By \eqref{B-oldh} and Lemma~\ref{B-transfer}
it remains to verify \eqref{B-good} for $h_1$.

Follow a particle ending at distance $0<r_s\le h_1$ from $z(s)$
on the lift. Write $r_v$ for its distance at time $v$ and set
$U_v=1+(s-v)Q/2$. Assume on a backward interval ending at $s$
that $r_v\le2r_s/U_v^2$. On its portion where $j\le U_v<2j$,
$j$ dyadic, we have $r_v\le2h_1/j^2$ and $s-v\le4j/Q$.
For $\theta=1/2,1/4$, H\"older gives
\[
 \int_{s-4j/Q}^s V(v)^\theta\dd v
 \le (4j/Q)V_*(s)^\theta .
\]
In \eqref{B-upmod} the two terms involving $V$ gain factors
$j^{-1}$ and $j^{-3/2}$ from the distance. There are only $O(L)$
ranges since $Q\la R$. The integral of the maximum strain
difference along the moving segment is therefore at most
\[
 CL^C\left(\frac{\sqrt{h_1V_*}}Q+
     \frac{R^{1/2}V_*^{1/4}h_1^{3/4}}Q+R^{-1}\right).
\]
The second and third entries of \eqref{B-upnew} make the first
two terms in parentheses $O(L^{-K/2})$ and $O(L^{-3K/4})$,
respectively. The exponent in the prefactor is independent of
$K$. Choose $K$ first and then $R$ large enough that the bound
is below $\log(5/4)$.

The derivative of $\log r_v$ is the average strain on the
segment. Integrating \eqref{B-back} thus improves the assumed
bound to
\[
 r_v\le \tfrac54 e^{m^2\tau^2/4}\,r_s/U_v^2<2r_s/U_v^2 .
\]
By continuity the estimate holds back to the start of the
stage. It gives \eqref{B-good} for every such particle, which
proves the claim.

\subsection{Averaging over the time scale of the strain}

For each active zero we now prove
\begin{equation}\label{B-pay}
 \int_0^t\frac{\Pi(s)}{h(s)}\dd s\la R^{58/45}L^C .
\end{equation}
The difficulty is to integrate a product of the pressure with a
power of $V_*$. Both factors can be large on a short interval.
To exploit the lower limit $1/Q(s)$ in $V_*$ we group times by
the size of $Q$.

For dyadic $A\ge1$ let $E_A=\{s\in[0,t]:A\le Q(s)<2A\}$.
Use a grid of intervals $I$ of length $\delta/A$,
$\delta=1/(16(1+m^2))$, retaining all cells meeting $E_A$.
Count their full lengths, including at the ends of $[0,t]$.
Write $S_A=\sum_I |I|$ and $V_I=\sup_{I\cap E_A}V_*$.
We first establish the three estimates
\begin{align}
 \int_{I\cap E_A}\Pi\dd s &\la A ,
     \label{B-cellpressure}\\
 \sum_I |I| V_I &\la L\left(1+\int_0^t V\dd s\right),
     \label{B-cellbound}\\
 A^{7/2} S_A &\la R^{7/5}L^C .
     \label{B-cellnumber}
\end{align}

For \eqref{B-cellpressure}, start at the first point $s_0$ of the
closure of $I\cap E_A$. We have $Q(s_0)\le2A$ and
$(1/Q)'\ge-(1+m^2)/2$ by \eqref{B-ric} and $Q\ge1$.
Thus $Q\le4A$ up to the end $s_1$ of the cell in $[0,t]$.
Since $P\ge0$,
\[
 \int_{I\cap E_A}\Pi\dd s
 \le (s_1-s_0)(1+8A^2+m^2/2)+Q(s_0)\la A .
\]
This bound is independent of the number of times the strain
enters the band within the cell.

For \eqref{B-cellbound} each admissible averaging interval has
length at least $1/(2A)$. Denote by $I_j$ the cell $I$ enlarged
by $2^j/A$ on both sides. For a length $\ell$ between
$2^{j-1}/A$ and $2^j/A$ the average is at most
$2A\,2^{-j}\int_{I_j} V$. It is enough to take $0\le j\le J$
with $J$ the first integer such that $2^J/A\ge T+1/A$,
since $V$ is extended by zero. We have $J=O(L)$ by
\eqref{B-Jbound}. For fixed $j$ the enlarged cells overlap at
most $C2^j$ times. Bounding the supremum by the sum and using
$S_A\le t+2\delta/A$ proves \eqref{B-cellbound}.

Finally pick $s_I\in I\cap E_A$. On the interval of length
$\delta/A$ preceding $s_I$, as far back as time zero, the same
inequality for $(1/Q)'$ gives
\[
 \frac1{Q(v)}\le\frac1{Q(s_I)}+\tfrac12(1+m^2)(s_I-v)
 \le\frac2A .
\]
For $A>2Q(0)$ this whole interval is inside $[0,t]$.
The intervals chosen in this way have bounded overlap, since
there is one per grid cell. Integrating $Q^{7/2}$ and using
\eqref{B-qpressure} gives \eqref{B-cellnumber}. For bounded $A$
the estimate follows from $S_A\la1$. In particular
\[
 A S_A=(A^{7/2}S_A)^{2/7}S_A^{5/7}\la R^{2/5}L^C .
\]

We can now integrate the four terms in
\[
 \frac1h\le\frac1{h_1}
 \la L^K\left(1+\frac{V_*}{Q^2}
 +\frac{R^{2/3}V_*^{1/3}}{Q^{4/3}}+\frac{R^{6/5}}{Q^2}\right).
\]
Against $\Pi\dd s$ the first and last terms cost at most
$CR^{4/5}L^C$ and $CR^{6/5}L^C$ by \eqref{B-qpressure}.
On one band, \eqref{B-cellpressure} gives
\[
 \int_{E_A}\frac{\Pi V_*}{Q^2}\dd s
 \la \sum_I |I| V_I \la R^{16/15}L^C
\]
by \eqref{B-cellbound} and \eqref{B-rough}. For the remaining
term use H\"older on the cells to get
\begin{align*}
 R^{2/3}\int_{E_A}\frac{\Pi V_*^{1/3}}{Q^{4/3}}\dd s
 &\la R^{2/3} A^{2/3}\sum_I |I| V_I^{1/3}\\
 &\le R^{2/3}\left(\sum_I |I|V_I\right)^{1/3}(A S_A)^{2/3}\\
 &\la L^C R^{2/3+16/45+4/15}=L^C R^{58/45}.
\end{align*}
There are $O(L)$ nonempty bands. This proves \eqref{B-pay}.

Return to \eqref{B-minshell} with the larger radius $h$. The
powers $1/3$ and $2/3$ eliminate the length scale,
\[
 \min\left\{\frac{\Pi}{l},\frac{\sqrt{\Pi D}\sqrt l}{h}\right\}
 \le \left(\frac{\Pi}{l}\right)^{1/3}
     \left(\frac{\sqrt{\Pi D}\sqrt l}{h}\right)^{2/3}
 =\left(\frac{\Pi}{h}\right)^{2/3}D^{1/3}.
\]
The $Cl$ errors form a geometric series, and only $O(L)$ scales
require this last bound. H\"older in time, \eqref{B-pay} and
\eqref{B-sumd} therefore give
\begin{equation}\label{B-smallA}
 \int_0^t\mathcal A\dd s\la R^{134/135}L^C,\qquad
 \frac{134}{135}=\frac23\cdot\frac{58}{45}+\frac13\cdot\frac25 .
\end{equation}
The exponent is strictly less than one. Inserting this estimate
in \eqref{B-dissf}, with $Y\le R$ and the same endpoint bounds
as in \eqref{B-rough}, gives
\begin{equation}\label{B-smallU}
 \int_0^t V\dd s\la R .
\end{equation}

\section{One-sided moments on disjoint sets}\label{sec:B7}\label{B-disjoint}

The full moments control the primitives at every center by
\eqref{B-upprimitive}. But in applying the Hardy inequality to their
sum we would count the same arc at several centers. To recover a
bound for $\F$ we shall assign each principal arc to just one center
and use the resulting moments with coefficient $c=99/100$.

If all principal arcs have the same sign, every pair of opposite signs
in $\F'$ has an omitted endpoint. By Lemma~\ref{B-fisher} and the estimate
for these pairs in Section~\ref{sec:B6},
$\F'\le C(Y+\|q\|_\infty)$. In this case we put
$B_{\rm loc}=D_{\rm loc}=\mathcal C=0$ and pass to Section~\ref{sec:B9}.

\subsection{Assignment of the principal arcs}

Suppose both principal signs occur. At each retained upward crossing
$b_i\in\Sel$ consider the two adjacent intervals between retained zeros
on the lift. On the principal arcs in the interval to the right set
$p_i(r)=w(b_i+r)$, and on those in the interval to the left set
$n_i(r)=-w(b_i-r)$. Extend each function by zero to the rest of $r>0$.
In particular, the profiles contain no periodic copies. They are
nonnegative and Lipschitz, since $w$ vanishes at all the endpoints.
The assignment is material throughout the stage, even if omitted arcs
separate the components of a support.

For each profile $v=p_i,n_i$ put
\[
 F_v(\log r)=r^{-3/2}\int_0^r v(s)\dd s,\qquad
 B(v)=\fp\int_0^\infty\frac{v(r)}{r^2}\dd r .
\]
The subtraction at $r=\eta$ is $v'(0+)\log(1/\eta)$. The slope is
constant by \eqref{B-flow}, and is zero if the profile vanishes near
the center. Summing over both families gives
\[
 B_{\rm loc}=\sum_v B(v),\qquad D_{\rm loc}=\sum_v\D(F_v).
\]

On each assigned arc measure $x$ from the endpoint $z$ facing the
center. Since $x\le r$, the one-arc Hardy inequality of
Section~\ref{sec:B6} bounds the moment off the endpoint strips by the
Fisher integral there plus a constant. The far strip costs $O(1)$.
If $z\ne b_i$ and $k_z>0$, the near strip also costs $O(1)$, since
$r\ge 3k_z$ there by the separation in Lemma~\ref{B-budget}.
When $z=b_i$ and $k_z>0$, the finite part on that strip is
$s_z\log k_z+O(1)$. A degenerate endpoint needs no strip.
Summing, and using $\sum_{k_z>0}s_z|\log k_z|\la 1+\log\sH$, gives
\begin{equation}\label{B-unique}
 \begin{aligned}
 B_{\rm loc}&\le \F+C(1+\log\sH),\\
 \F-cB_{\rm loc}&\ge (1-c)\F-C(1+\log\sH).
 \end{aligned}
\end{equation}
Indeed the Fisher integrals on the right of the individual Hardy
inequalities are over disjoint arcs. The integral off all strips
differs from $\F$ by $O(1+\log\sH)$.

\subsection{The sign of a source}

In coordinates moving with $b_i$, the relative velocity on the right
is $u(b_i+r)-u(b_i)$. Differentiating the moment cut off at $\eta$,
then letting $\eta$ tend to zero, gives
\[
 \frac{d}{dt}B(p_i)=p_i'(0+)q_{b_i}
 +2\int_0^\infty\frac{p_i(r)}{r^2}
 \left(q(b_i+r)-\frac{u(b_i+r)-u(b_i)}r\right)\dd r .
\]
The flux at $\eta$ tends to the first term, and all moving endpoints
away from zero have zero density. On the left the same formula applies
to $n_i$ with reflected vorticity $-w(b_i-r)$, strain $q(b_i-r)$ and
relative velocity $u(b_i)-u(b_i-r)$.

For the right-hand profile, a unit of signed vorticity at $b_i+y$
on the lift contributes to the integral in $\pi\,dB(p_i)/dt$ with
kernel
\begin{equation}\label{B-source}
 T(r,y)=\frac2{r^3}\left(\frac r{r-y}-\log\frac{|r-y|}{|y|}\right).
\end{equation}
Here the strain contributes the Hilbert kernel and the velocity
difference its integral from $0$ to $r$, with principal values at the
pole. Writing $\theta=r/(r-y)$, the expression in parentheses becomes
$\theta+\log|1-\theta|$. Thus
\[
 T(r,y)<0\quad(y<0\ \text{or}\ y>r),\qquad
 |T(r,y)|\la\frac1{r|r-y|^2}\quad(|r-y|\ge2r).
\]
In particular the combined kernel has an absolutely summable tail over
periods. The partial fractions of the cotangent therefore give precisely
the periodic strain minus its average in the displayed derivative.
On the profile $p_i$ itself, \eqref{B-oneside} with source $+p_i$ in
place of $-p_i$ gives the contribution $+\D(F_{p_i})$. Reflection gives
$+\D(F_{n_i})$ on the other side.

Let $w_{\rm om}$ equal $w$ on omitted arcs and zero elsewhere. Since
the endpoints are zeros, its weak derivative is $w_x$ restricted to
these arcs. Lemma~\ref{B-omit} and \eqref{B-element} give
$\|w_{\rm om}\|_\infty\la1$ and $\|w_{\rm om}'\|_2\la Y$.
Splitting the Hilbert integral at $Y^{-4}$ and using the
$1/2$-H\"older bound on the inner interval gives
$\|Hw_{\rm om}\|_\infty\la\log(\mathrm eY)$.
For $r\ge k_{b_i}$ the absolute Hardy bound in \eqref{B-hardy}
therefore gives a cost $CY\log(\mathrm eY)$ in the derivative.
For $0<r<k_{b_i}$ the difference between $Hw_{\rm om}$ and its
average is $O(Y\sqrt r)$ by the $L^2$ bound on its derivative.
Since $p_i(r),n_i(r)\la r$ on this strip, the integral there costs
at most $CY\sqrt{k_{b_i}}$.

\subsection{Pairs of opposite signs}

Take $x<x'$ on the lift with $x$ counted modulo $2\pi$.
In $\pi\F'$ the coefficient of $8|w(x)w(x')|/(x'-x)^3$ is $+1$
for a negative point followed by a positive one, $-1$ for the reverse
order, and zero for equal signs. This follows by summing $\sigma_z$
between the points in Lemma~\ref{B-fisher}. Pairs with an omitted
endpoint cost $O(Y)$ by Section~\ref{sec:B6}.

If a positive principal point precedes a negative one, the negative
source has $y>r$ in the coordinates of the positive profile.
The reflected coordinates at the negative point have the same
property. By \eqref{B-source} both moment contributions are nonnegative
in $\pi B_{\rm loc}'$. Thus all three terms of this pair can be dropped
in an upper bound for $\pi(\F-cB_{\rm loc})'$.

In the other order write the points as $b_i-r$ and $b_j+s$.
The assignment gives
\[
 b_i-r<b_i\le b_j<b_j+s
\]
on the same lift. Put $h=b_j-b_i$ and $d=r+s+h$. The two sources
now lie to the left of the respective origins in the oriented
coordinates. Since $T(r,-y)=-2K(r,y)$ for $y>0$, the kernel
multiplying $n_i(r)p_j(s)$ in $\pi(\F-cB_{\rm loc})'$ is
\begin{equation}\label{B-pairK}
 \begin{aligned}
 J^h(r,s)&=\frac8{d^3}-2c\big(K(r,s+h)+K(s,r+h)\big),\\
 K(r,y)&=r^{-3}\left(\log(1+r/y)-\frac r{r+y}\right)>0 .
 \end{aligned}
\end{equation}
For $h\ge1$ we can discard the two negative terms. The sum of the
remaining Fisher terms over all such images is $O(M^2)$ by summability
of the inverse cube. For each ordered pair of centers let
$h_{ij}\in[0,2\pi)$ be the representative of $b_j-b_i$.
There is at most one lift with $0\le h<1$. For this lift the entire
two profiles occur in the indicated order. Write
\[
 \mathcal C=\sum_{i,j:\,h_{ij}<1}
 \int_0^\infty\!\!\int_0^\infty
 J^{h_{ij}}(r,s)n_i(r)p_j(s)\dd r\dd s .
\]
The terms $i=j$ are included.

\subsection{Pairs of the same sign}

Two principal points of equal sign in different retained intervals
on the lift have an active zero between them by Section~\ref{sec:B2}.
Thus, at separations below one, their product integrated against the
inverse cube of their separation costs at most $C\mathcal A$.
At larger separations any bounded number of periods costs $CM^2$.
These bounds allow multiplicities depending on $K_Z$.

We use the following common error bound here and in
Section~\ref{sec:B8}. Set $\delta=1/1000$ and
\[
 \mathcal R=L^C\left(R^{2\delta}(\mathcal A+M^2)
               +R^{-\delta/2}V+1+M\sqrt V\right),
\]
where the fixed exponent of $L$ may be increased. Then
\begin{equation}\label{B-rem}
 \int_0^t\mathcal R\dd s\la L^C R^{1-1/2000}.
\end{equation}
Indeed, \eqref{B-sumd} gives $\int_0^t M^2\dd s\la L^C R^{4/15}$,
so \eqref{B-smallU} and Cauchy--Schwarz give
$\int_0^t M\sqrt V\dd s\la L^C R^{2/15+1/2}$. For the term
in $\mathcal A$ use \eqref{B-smallA} and
$134/135+2\delta<1-\delta/2$.
We shall also use the two mass bounds
\begin{equation}\label{B-two}
 m_i(a):=\int_{-a}^a |w(b_i+x)|\dd x
 \la \min\{R a^2,L\sqrt V\,a^{3/2}\}.
\end{equation}
The first follows from $|w(b_i+x)|\la R|x|$ in the proof of
Lemma~\ref{B-budget}, and the second from \eqref{B-upprimitive} up
to $a=8\pi$. Periodicity extends both to any fixed bounded range.

Consider a positive point $b_i+r$ and a principal positive source
$b_i+y$ outside the copy of $p_i$ containing that point. Then $y>r$
or $y<0$. In the latter case
\[
 |y|\gtrsim R^{-1}L^{-2}.
\]
Indeed the preceding retained interval contains a negative principal
arc with an active endpoint $z$. By the construction in
Section~\ref{sec:B4} the arc has length at least $16d_z$, and
\eqref{B-oldh} applies with $Q\ge1$.

Since $r\le2\pi$, the sources with $|y|>8\pi$ cost at most
$CM\int_0^\infty p_i(r)\dd r/r\la CL M\sqrt V$, by summing
\eqref{B-two} over dyadic radii. For the remaining sources write
$d=|r-y|$. When $d\le2r$ and $y>r$,
$\big|\theta+\log|1-\theta|\big|\le r/d$. When $d\le2r$ and $y<0$,
$r\le d$ and $\log(d/|y|)\la L$ by the lower bound just proved.
For $d>2r$ the linear term in the logarithm cancels.
Consequently
\[
 |T(r,y)|\la L R^\delta d^{-3}
 \qquad(d\le R^\delta r).
\]
These pairs lie in different retained intervals, so their total
cost is at most $CL R^\delta(\mathcal A+M^2)$.

For $d>R^\delta r$ we may take $R^\delta\ge2$.
On dyadic shells $r\asymp a$, $d\asymp l$ we have $|y|\asymp l$
and $a\la lR^{-\delta}$. By \eqref{B-two} the cost per pair of
shells is bounded by
\[
 \frac{C m_i(2a)m_i(Cl)}{a l^2}
 \la \min\{R^2 a,L^2V\sqrt{a/l}\}.
\]
For $l\ge R^{-4}$ sum the second bound first in $a$, gaining
$R^{-\delta/2}$, then over $O(L)$ choices of $l$. For $l<R^{-4}$
the first bound sums to $O(R^{-2})$. Reflection gives the same
estimate for negative pairs. Including the fluxes, which are bounded
by $C\|q\|_\infty$, we have proved
\begin{equation}\label{B-before}
 \pi(\F-cB_{\rm loc})'
 \le -cD_{\rm loc}+\mathcal C+
 C\big(\mathcal R+\|q\|_\infty+Y\log(\mathrm eY)\big).
\end{equation}

\section{A simultaneous comparison of the mixed terms}\label{sec:B8}

Each profile occurs once in $D_{\rm loc}$ but can occur many times
in $\mathcal C$. A separate estimate for each mixed integral would
therefore lose a factor depending on the number of centers. In a
Laplace integral for $(r+s+h)^{-k}$ the separation $h$ enters through
a single factor $e^{-\xi h}$. This factor will let us compare the two
families at once. Each profile will then occur just once on the
diagonal, and all off-diagonal terms will pair points of the same sign.

\begin{lemma}\label{B-multi}
With $c=99/100$ one has
\[
 \mathcal C\le \frac{10-4c}{4\pi}D_{\rm loc}+C\mathcal R .
\]
\end{lemma}

\begin{proof}
\emph{Comparison of kernels.}
Fix $h=h_{ij}<1$ and write $d=r+s+h$. Passing from the densities
in \eqref{B-pairK} to their primitives replaces $J^h$ by
\begin{equation}\label{B-kernel}
 \begin{aligned}
 H^h&=(rs)^{5/2}\partial_r\partial_s J^h\\
 &=(rs)^{5/2}\left[\frac{96}{d^5}
 -\frac{2c}{d^3}\left(\frac{d+2r}{r^2(s+h)}
                    +\frac{d+2s}{s^2(r+h)}\right)\right]
 \end{aligned}
\end{equation}
against $F_{n_i}(\log r)F_{p_j}(\log s)\dd\log r\dd\log s$.
Indeed $K_{ry}=(3r+y)/(r^2y(r+y)^3)$.
Each of $d^{-3}$, $K(r,s+h)$ and $K(s,r+h)$ tends to zero at
infinity in either variable and has nonnegative mixed derivative.
It is therefore the integral of its mixed derivative on
$[r,\infty)\times[s,\infty)$. Tonelli's theorem gives the asserted
formula term by term, including at $h=0$. To see finiteness, each
weighted derivative is bounded by its value at $h=0$, which is
$O(\sqrt{rs}/(r+s))$. Both $F_v(\log r)$ and $F_v'(\log r)$ are
$O(\sqrt r)$ at zero and $O(r^{-3/2})$ at infinity, with the prime
denoting differentiation in the logarithmic variable.

Put $D_r=r\partial_r$, $D_s=s\partial_s$ and
\[
 W_j^h=\left(\frac{\sqrt{rs}}d\right)^j,\qquad
 G^h=8W_3^h+(9-4c)W_1^h .
\]
The useful comparison is
\begin{equation}\label{B-major}
 H^h\le D_rD_sG^h .
\end{equation}
For $u=rs/d^2$ and $v=h/d$, differentiation at fixed $h$ gives
\[
 D_rD_sW_j^h=W_j^h\left[j^2(v/2-1/4)+j(j+1)u\right].
\]
Using $(r+h)(s+h)/d^2=u+v$ in \eqref{B-kernel} now gives
\[
 \frac{u+v}{\sqrt u}(D_rD_sG^h-H^h)
 =\frac9{50}\big[200u^2v+u(178v^2-41v+4)+v(11v^2-8v+4)\big].
\]
Both quadratics have positive leading coefficient and negative
discriminant. This proves \eqref{B-major}. The two primitives are
nonnegative, so we can integrate this inequality before transferring
the derivatives to them. Two integrations by parts in the log variables
give the upper bound
\[
 \iint G^h F_{n_i}'(\log r)F_{p_j}'(\log s)\dd\log r\dd\log s .
\]
The boundary terms vanish by the decay just noted and boundedness of
$G^h$ and its first log derivatives. The differentiated profiles can
have either sign.

\smallskip
\noindent\emph{The comparison over all centers.}
For $k=1,3$ and $\xi>0$ define
\[
 A_{v,k}(\xi)=\int_0^\infty
 F_v'(\log r)(\xi r)^{k/2}e^{-\xi r}\dd\log r .
\]
The Laplace integral for $d^{-k}$ gives
\[
 \iint W_k^h F_{n_i}'(\log r)F_{p_j}'(\log s)\dd\log r\dd\log s
 =\int_0^\infty e^{-\xi h} A_{n_i,k}(\xi)A_{p_j,k}(\xi)
   \frac{\dd\xi}{\Gamma(k)\xi}.
\]
Absolute convergence follows from $W_k^h\le 2^{-k}$ and integrability
of the log derivatives.

At fixed $\xi$ the matrix $E_{ij}=\exp(-\xi\dist_\T(b_i,b_j))$ is
positive semidefinite. Indeed the periodic extension of $e^{-\xi|x|}$
from $[-\pi,\pi]$ has the absolutely summable Fourier coefficients
\[
 \frac{1}{2\pi}\int_{-\pi}^{\pi} e^{-\xi|x|} e^{-imx}\dd x
 =\frac{\xi(1-(-1)^m e^{-\pi\xi})}{\pi(\xi^2+m^2)}>0
 \qquad(m\in\mathbb Z).
\]
For each $k$ set $a_i=|A_{n_i,k}(\xi)|$ and
$b_i^*=|A_{p_i,k}(\xi)|$. Since $h_{ij}<1$ implies
$h_{ij}=\dist_\T(b_i,b_j)$,
\[
 \sum_{i,j:\,h_{ij}<1}e^{-\xi h_{ij}}A_{n_i,k}A_{p_j,k}
 \le a^{\mathsf T}E b^*
 \le \tfrac12\left(a^{\mathsf T}Ea+(b^*)^{\mathsf T}E b^*\right).
\]
The first inequality takes absolute values before adding the missing
pairs. The second follows by applying $E$ to $a-b^*$.
Both coefficients in $G^h$ are positive, so we may integrate these
bounds and add them with their respective weights.

\smallskip
\noindent\emph{The diagonal.}
Here $E_{ii}=1$ and the absolute values disappear on squaring.
Reversing the Laplace integral gives, for each $F=F_v$, one half
of the quadratic form with kernel $G^0$ acting on $F'$.
In the difference variable $x=\log r-\log s$ one has
$W_1^0=\tfrac12\operatorname{sech}(x/2)$ and $W_3^0=(W_1^0)^3$.
By the transforms in Section~\ref{sec:B5}, the multiplier on $F$,
before the factor $1/2$, satisfies
\[
 \pi\zeta^2(10-4c+4\zeta^2)\operatorname{sech}(\pi\zeta)
 \le \frac{10-4c}{2\pi}\,2\pi\zeta\tanh(\pi\zeta).
\]
Indeed, with $x=\pi|\zeta|$, the inequality follows from
$\sinh x\ge x+x^3/6$ and $4/(\pi^2(10-4c))\le1/6$.
The multiplier $2\pi\zeta\tanh(\pi\zeta)$ is that of $\D$.
Thus the sum of all diagonal terms is at most
$(10-4c)D_{\rm loc}/(4\pi)$.

\smallskip
\noindent\emph{The off-diagonal terms.}
For $k=1,3$ we have
\[
 |A_{v,k}(\xi)|\la\sqrt\xi
   \int_0^\infty e^{-\xi r/2}\frac{v(r)}r\dd r.
\]
To see this, use $F_v'(\log r)=r^{-1/2}v(r)-(3/2)F_v(\log r)$
and $x^{k/2}e^{-x}\le C\sqrt{x}\,e^{-x/2}$.
For the primitive term interchange the integrals and use
$\int_r^\infty e^{-\xi y/2}y^{-2}\dd y\le e^{-\xi r/2}/r$.
After integration in $\xi$, two profiles $v_i,v_j$ from the same
family at distinct centers therefore cost at most
\begin{equation}\label{B-off}
 C\int_0^\infty\!\!\int_0^\infty
 \frac{v_i(r)v_j(s)}{rs\,S}\dd r\dd s,\qquad
 S=r+s+\dist_\T(b_i,b_j).
\end{equation}

If $\min(r,s)\ge R^{-\delta}S$, then $(rsS)^{-1}\le R^{2\delta}S^{-3}$.
Choose lifts of the centers attaining their circular distance and lift
the assigned intervals with them. The physical points are at distance
at most $S$ and lie in different retained intervals. An active zero
separates them. At distances below one the inverse cube of the
physical distance is controlled after integration by $C\mathcal A$,
and larger distances cost $CM^2$. Thus this region contributes at
most $CR^{2\delta}(\mathcal A+M^2)$.

In the remaining region take dyadic shells $r\asymp a$, $s\asymp b$,
$S\asymp l$. Then $a,b\la l$ and $\min(a,b)\la R^{-\delta}l$.
By \eqref{B-two} the cost on each box is at most
\[
 C\min\left\{\frac{R^2ab}{l},\,
             L^2V\,\frac{\sqrt{ab}}l\right\}.
\]
For fixed $l\ge R^{-4}$ the sum of $\sqrt{ab}/l$ over these shells
is $O(R^{-\delta/2})$, by summing first over the smaller variable.
There are $O(L)$ such scales since $S\le5\pi$. For $l<R^{-4}$ the
first bound sums to $O(R^2l)$ at each scale, hence to $O(R^{-2})$
in all. These estimates bound the entire off-diagonal contribution
by $C\mathcal R$ and complete the proof.
\end{proof}

\section{The estimate on a finite time interval}\label{sec:B9}

\begin{proof}[Proof of Theorem~\ref{B-global}]
Restart the clock at the beginning of a stage and take any regular time $t$ in that stage. If there are no active labels, Lemma~\ref{B-omit} bounds the vorticity and the logarithmic estimate of Section~\ref{sec:B4} suffices. Otherwise fix $R=R(t)$ and $L=\log(eR)$.

With two principal signs the coefficient of $D_{\rm loc}$ in~\eqref{B-before} after Lemma~\ref{B-multi} is at most
\[
 -c+\frac{10-4c}{4\pi}<0,\qquad c=\frac{99}{100}.
\]
With one principal sign use the direct estimate at the beginning of Section~\ref{sec:B7}. In both cases, integration up to any $v\le t$ gives
\[
 (\F-cB_{\rm loc})(v)
 \le C + C R^{1-1/2000} L^C
        + C\int_0^v Y(s)\log(\mathrm e Y(s))\dd s .
\]
Here we used~\eqref{B-rem} and $\int_0^t\|q\|_\infty\dd s\la R^{17/30}L^C$ from~\eqref{B-element} and~\eqref{B-sumd}. Lemma~\ref{B-budget} bounds the initial Fisher finite part. For the initial moments,~\eqref{B-hardy} bounds the integrals off the center strips. At a simple center the finite part on each side of its strip is either zero or $s_z\log k_z+O(1)$, according to whether the incident arc was omitted or assigned. This gives a two-sided bound. The initial auxiliary integral, which depends on $R$, has already been accounted for in~\eqref{B-sumd}.

With one principal sign the left side is $\F(v)$. With both signs it bounds $(1-c)\F(v)-C(1+\log\sH(v))$ from below by~\eqref{B-unique}. By~\eqref{B-sumM} both the error and $M(v)$ grow sublinearly in $R$. Taking the supremum in $v$ gives
\begin{equation}\label{B-final}
 R(t)\le C\left(1+R(t)^{1-1/2000}\log^C(\mathrm e R(t))
          +\int_0^t R(s)\log(\mathrm e R(s))\dd s\right).
\end{equation}
The distinction between $R(t)$ and $R(s)$ matters here. We chose the auxiliary profile using the final bound $R(t)$. The estimate for the omitted arcs uses only $Y(s)$ and therefore retains the running bound $R(s)$ in the integrand.

Above a fixed threshold the middle term on the right, including its constant, is at most $R(t)/2$. Increasing the constant below this threshold gives
\[
 R(t)\le\mathfrak R(t)
   :=C_*\left(1+\int_0^t R(s)\log(\mathrm e R(s))\dd s\right),
 \qquad C_*\ge1 .
\]
Since $(\log\log(\mathrm e\mathfrak R))'\le C_*$, we obtain
\[
 R(t)\le \exp\!\big((1+\log C_*)e^{C_*t}-1\big).
\]
This controls $\log\sH$ throughout the stage.

Let $B=\int\|q\|_\infty\dd s$ on a completed stage. The Jacobian lies between $e^{-B}$ and $e^B$. Formula~\eqref{B-flow} gives
\begin{equation}\label{restart}
 \Delta_{\rm new}\ge e^{-B}\Delta_{\rm old},\qquad
 \mu_{\rm new}(\rho)\ge e^{-B}\mu_{\rm old}(e^{-B}\rho) .
\end{equation}
Indeed a point at distance at least $\rho$ from the new zeros has a preimage at distance at least $e^{-B}\rho$ from the old ones. At the next restart Lemma~\ref{B-omit} needs the modulus only at a radius fixed by the norm and spacing bounds already obtained. The slopes are unchanged. Iterating~\eqref{restart} thus requires only finitely many values of the original modulus, since there are at most $(K_Z+1)\lceil T/\tau\rceil$ stages and $\tau$ is bounded below in terms of the initial norm.

The norm estimate gives the second term of~\eqref{B-goal} directly,
\[
 \int_0^t\sum_{z\in Z(s)}|q(s,z)|\dd s
 \le C K_Z T\sup_{0\le s\le t}\|w(s)\|_{H^3}.
\]
A finite maximal time would contradict local continuation. Higher regularity persists, and applying the forward result to $-w_0$ and reversing time and sign gives the backward solution. Uniqueness follows from the local theory.
\end{proof}

\section{Expansion at two competing minima}\label{sec:selection4}\label{proofA}

Four simple zeros give two competing minima of the primitive.
The exchange in Proposition~\ref{exchange} prevents us from fixing
one of them in advance. We shall see what a finite singular time
would require of both.

\begin{corollary}[Four simple zeros]\label{A-global}\label{claimfour}
For smooth real initial vorticity of mean zero with exactly four zeros,
all simple, the unique solution of \eqref{mainDG} is smooth for all
positive and negative times.
\end{corollary}

This is a special case of Theorem~\ref{B-global}. We now give a proof
that does not use Sections~\ref{sec:B7}--\ref{sec:B9}. The cancellation
in \eqref{threeweights} will take the place of the simultaneous comparison.
To use it we shall need information about both minima at the same time.

Suppose the maximal forward time $T$ is finite. Constants in this
proof may depend on $T$ and $w_0$. In the mean-zero case we have
\begin{equation}\label{A-dg}
 D_t w=qw,\qquad u_x=q=Hw,\qquad f=Hu,\qquad f_x=-w .
\end{equation}
Write $a_1,b_1,a_2,b_2$ for the four material zeros in cyclic order,
with $a_i\in Z_-$ and $b_i\in Z_+$. Thus $f$ has minima at the $a_i$
and maxima at the $b_i$. For a zero $z(t)=X(t,z_0)$, \eqref{B-flow}
gives
\begin{equation}\label{A-flow}
 J(t,z_0)=\exp\left(\int_0^t q_z(s)\dd s\right),\qquad
 w_x(t,z(t))=w_0'(z_0).
\end{equation}

\begin{lemma}\label{A-main}
Under the hypothesis $T<\infty$, each of the two downward labels $a_0$
satisfies
\begin{equation}\label{A-necessary}
 J(t,a_0)\longrightarrow\infty\quad(t\uparrow T),\qquad
 q(t,X(t,a_0))\ge\frac2{T-t}\quad(0\le t<T).
\end{equation}
The difference $f(t,a_1(t))-f(t,a_2(t))$ takes both strict signs
on every interval $(t_0,T)$.
\end{lemma}

\subsection{A minimum with bounded strain}

We devote the rest of this section to the proof of Lemma~\ref{A-main}.
In this section we call a label \emph{active} if
$y(t,\alpha)=J(t,\alpha)^{-1/2}$ tends to zero at $T$. This condition
refers to the whole lifespan and replaces the stage convention of
Section~\ref{sec:B2}. With the same nonnegative pressure $P$ as in
\eqref{B-pressure},
\begin{equation}\label{A-pressure}
 D_tq=\tfrac12(q^2-w^2)-P,\qquad
 y_{tt}=\frac{w_0^2}{4y^3}+\tfrac12 P(t,X)y .
\end{equation}
In particular $y$ is convex. While it decreases,
$y_t^2+w_0^2/(4y^2)$ is nonincreasing, so when $w_0(\alpha)\ne0$
$y^2\ge w_0^2/(w_0^2+q_0^2)$, where $q_0=Hw_0$. Hence only zeros
can be active.

In fact $J$ is uniformly bounded on every compact set of labels
disjoint from the active ones. Otherwise there are $t_j\uparrow T$
and $\alpha_j\to\alpha$ in that set with $y(t_j,\alpha_j)\to0$.
The convex chord from $0$ to $t_j$ gives $y(t,\alpha)\le1-t/T$
at each fixed $t<T$, a contradiction. On such a set $w(t,X)$ is
also bounded by \eqref{B-flow}. Some label must therefore be active,
since a bound on $\|w\|_\infty$ gives continuation by the last
estimate of Section~\ref{sec:B4}. At an active label the tangent
inequality $y+(T-t)y_t\le0$ yields $q=-2y_t/y\ge2/(T-t)$.
At an inactive zero $q^+$ is bounded, since $y$ is bounded below
and $y_t$ is nondecreasing.

By \eqref{min}, the strain at an absolute minimum is strictly positive
and that at an absolute maximum strictly negative. At a zero we have
\begin{equation}\label{A-crit}
 q_z'=\tfrac12 q_z^2-P_z,\qquad
 4\pi q_z=\int_\T [f(x)-f(z)]\csc^2\!\frac{x-z}{2}\dd x .
\end{equation}
Thus once $q_z$ is nonpositive it stays so. A material minimum which
remains global on a terminal interval has bounded strain there by
\cite[Lemma~9.1]{S3}, applied with initial time in that interval.
Ties are allowed in this assertion.

Suppose at least one minimum is inactive. We can choose an inactive
minimum $B$ which is global at arbitrarily late times. Indeed, if the
other minimum were active and eventually always global, the preceding
bound would contradict its strain lower bound. If both are inactive
the choice is immediate. Write $A$ for the other minimum. The sign
rule in \eqref{A-crit} now gives $q_B>0$ throughout. Integrating its
evolution equation yields
\begin{equation}\label{A-PB}
 0<q_B\le C,\qquad \int_0^T P_B\dd t<\infty,\qquad
 E=1+\sqrt{P_B}\in L^2(0,T).
\end{equation}

We use this pressure bound to compare increments at different
distances from $B$. Recall the analytic function of \eqref{B-trace}
with boundary values
\begin{equation}\label{A-trace}
 L(s)=\frac{(u+if)(B+s)-(u+if)(B)}s=V(s)+iG(s),\qquad
 \|L\|_{H^{1/2}(\R)}\le C\sqrt{P_B}.
\end{equation}
For an interval $I$ write $L_I$ for the average. The double integral
for the homogeneous seminorm gives
\[
 \frac1{|I|}\int_I |L-L_I|^2\dd s
 =\frac1{2|I|^2}\iint_{I^2}|L(s)-L(v)|^2\dd s\dd v\la E^2 .
\]
Thus averages on adjacent or nested intervals of comparable lengths
differ by $O(E)$. The Fourier estimate following \eqref{B-trace} gives
$|L_I|\la E\sqrt{\log(e/|I|)}$ for $|I|\le1$. It holds as well for
smooth averages obtained by rescaling a fixed test function.

\subsection{Excluding expansion at an upward crossing}

Suppose an upward crossing $b$ is active. Its strain is positive, so
the other upward crossing $c$ must be a global maximum of $f$ at
every time. After reflecting by $w(x)\mapsto-w(-x)$ if necessary,
the order and signs on a lift are
\[
 A\ \mathop{<}^{-}\ b\ \mathop{<}^{+}\ B\
   \mathop{<}^{-}\ c\ \mathop{<}^{+}\ A+2\pi .
\]
All labels of the closed arc $[B,c]$ are inactive. Thus both $J$
and $|w|$ are bounded there. We need the stronger estimate
\begin{equation}\label{A-arm}
 \int_B^c\frac{|w(y)|}{y-B}\dd y\le C .
\end{equation}
It matters here that this arc itself may shrink.

Put $r=c-B$ and $s=X(t,B_0+\eta)-B(t)$ for $0<\eta<r(0)$.
When $s\le r/2$ we claim that
\[
 (\log(r/s))'=V(r)-V(s)\le CE\sqrt{1+\log(r/s)} .
\]
We first move each evaluation into the upper half-plane. For $x=r,s$
and $h=x/4$, the relation $V=-H_\R G$ gives
\[
 V(x)-\Re L(x+ih)
 =\frac1\pi\pv\int_\R
 (G(y)-G(x))\frac{h^2}{(y-x)((y-x)^2+h^2)}\dd y .
\]
For $|y-x|<h$ with $y\in(0,r)$ the difference is $O(|y-x|/x)$
by boundedness of $w$ on this arc. This covers the entire inner
interval at $s$. At $r$ the part with $y>r$ is nonpositive, since
\[
 G(y)\le\frac{f(c)-f(B)}y\le G(r).
\]
The kernel restricted to $|y-x|\ge h$ has mean zero and uniformly
bounded $\dot H^{-1/2}(\R)$ norm. Indeed at scale one it is in $L^2$
and has finite first absolute moment, so its Fourier transform is
$O(|\xi|)$ at zero. The norm is invariant under the dilation of this
kernel. The outer integral is therefore $O(E)$ by \eqref{A-trace}.
It follows that $V(r)\le\Re L(r+ir/4)+CE$ and
$|V(s)-\Re L(s+is/4)|\le CE$.

For the two interior values, \eqref{B-trace} and Cauchy--Schwarz
give the desired bound since
\[
 \int_0^\infty
 \left|e^{(i-1/4)r\xi}-e^{(i-1/4)s\xi}\right|^2\frac{\dd\xi}{\xi}
 \la 1+\log(r/s).
\]
Use $O(r\xi)$ for the difference below $1/r$, a constant up to
$1/s$, and exponential decay thereafter. Integrating the inequality
for $\sqrt{1+\log(r/s)}$ from time zero or the last time $s=r/2$
and using \eqref{A-PB} gives
$\log(r/s)\le 2\log(r(0)/\eta)+C$. Thus \eqref{B-flow} gives
$|w(B+s)|\le C\eta\le C(s/r)^{1/2}$. Integration proves \eqref{A-arm}.

We next compare the masses of the two arcs incident to $A$. Set
\[
 d=b-A,\quad p=A+2\pi-c,\quad
 m_P=f(c)-f(A),\qquad m_N=f(b)-f(A).
\]
On the forward semicircle from $b$ the positive part of $f-f(b)$
is bounded by the mass accumulated on $[B,c]$ before the point in
question. Indeed $f$ first decreases to $f(B)$, increases only on
$[B,c]$ before the next minimum, and is at most $f(b)$ from that
minimum to $b+2\pi$. Interchanging the integrals bounds the positive
contribution to \eqref{A-crit} by
$C\int_B^c |w(y)|/(y-b)\dd y\le C$ by \eqref{A-arm}.
On the backward semicircle the positive part vanishes up to distance
$d$ and is at most $m_P$ thereafter. Since $q_b\to\infty$, we obtain,
near $T$,
\[
 d\le\pi,\qquad m_P\ge c_0 d q_b
\]
for some $c_0>0$.

Let $q_e$ be the strain due to the complement of $(A,b)$. The negative
arc $(A,b)$ contributes nonpositively at $b$, so $q_e(b)\ge q_b$.
At $x=A+s$, $0<s<d$, all positive exterior sources contribute
nonnegatively to $q_e(x)-q_e(b)$ by monotonicity of the cotangent.
For the positive arc lifted to $[c-2\pi,A]$, use
$-(\tfrac12\cot(z/2))'\ge z^{-2}$ on $(0,2\pi)$. Integration between
$x$ and $b$ gives a contribution at least
\[
 \frac{m_P}{\pi}\frac{d-s}{(p+s)(p+d)} .
\]
For a source $y\in[B,c]$ the kernel difference, apart from $1/\pi$,
is $K(y-b)-K(y-x)$ with $K(z)=\tfrac12\cot(z/2)$. Writing
$K(z)=1/z-1/(2\pi-z)+O(1)$ gives the upper bound
\[
 \frac1{y-B}+\frac1{2\pi-y+x}-\frac1{2\pi-y+b}+C .
\]
By \eqref{A-arm} and boundedness of $|w|$ the negative contribution
is bounded below by $-C-C\log((p+d)/(p+s))$.
If $p\ge d$ the logarithm is bounded. If $p<d$, it is at most
$(d-s)/(p+s)$, whereas the positive contribution is at least
$c_1q_b(d-s)/(p+s)$ for some $c_1>0$. Hence $q_e(x)\ge q_b-C$
throughout the open arc near $T$.

Skew-adjointness cancels the interaction of $(A,b)$ with itself. Thus
\[
 m_N'=2\int_A^b|w|q_e\dd x\ge2(q_b-C)m_N .
\]
Since $q_b\ge2/(T-t)$, this forces $m_N\to\infty$. Yet whenever
$B$ is global, $m_N\le f(c)-f(B)\le C$ by the bound on $[B,c]$.
Such times approach $T$, a contradiction.

\subsection{A subcritical moment on a ray}

We have excluded both upward crossings. Consequently $A$ must be the
only active label, since at least one label is active. We shall use
a moment localized about $A$. Its exponent will approach two from
below, so we first record how the quadratic identity
\eqref{B-oneside} changes with the exponent.

Let $\beta=2-\delta$ with $0<\delta<1/4$. For a compactly supported
nonnegative Lipschitz function $n$ on $[0,\infty)$ with $n(0)=0$,
extend $-n$ by zero to the left. Write $g=H_\R(-n)$,
$U(x)=\int_0^x g$, and $Q_j(n)=\int_0^\infty n(x)x^{-j}\dd x$.
Then, uniformly in $\delta$,
\begin{equation}\label{A-oneside}
 \int_0^\infty n(x)x^{-\beta}\big(2g(x)-\beta U(x)/x\big)\dd x
 \le C\delta Q_\beta(n)Q_1(n).
\end{equation}
To prove this, again put $r=1/x$, $\rho(r)=n(1/r)/r^2$ and
$a(r)=\int_r^\infty\rho$. After multiplication by $\pi$ and
symmetrization the kernel on $\rho(r)\rho(s)$ becomes
\[
 K_\beta(r,s)=rs\frac{r^\beta-s^\beta}{r-s}
 +\frac\beta2\left(r^{\beta+1}\log\frac{|r-s|}r
                 +s^{\beta+1}\log\frac{|r-s|}s\right).
\]
Its axis traces vanish. The distributional mixed derivative has the form
\[
 \partial_r\partial_s K_\beta
 =\frac\beta2(rs)^{\beta/2}(r+s)\fp\frac1{(r-s)^2}
   +O\big(\delta(r^{\beta-1}+s^{\beta-1})\big).
\]
Indeed for $d_\beta=(r^\beta-s^\beta)/(r-s)$ the first term of
$K_\beta$ gives $\beta d_\beta+rs\,\partial_r\partial_s d_\beta$
by homogeneity. The logarithms give
\[
 \frac\beta2\left[-(\beta+1)d_\beta+
 (r^{\beta+1}+s^{\beta+1})\fp\frac1{(r-s)^2}\right].
\]
After subtraction of the stated pole its remaining numerator
vanishes to second order on the diagonal by symmetry. On setting
$(r,s)=(1,z)$, $0\le z\le1$, the remainder thus has a bounded
$\beta$ derivative up to $z=1$. At $z=0$ the differentiated powers
are bounded as well, since $\beta-1\ge3/4$. The remainder vanishes
at $\beta=2$ by \eqref{B-oneside} and its kernel calculation.
Homogeneity gives the asserted error.

Integrate by parts against $a(r)a(s)$ as in Section~\ref{sec:B2}.
For $F(\log r)=r^{(\beta+1)/2}a(r)$, the pole gives
$-\beta\D(F)/2$ by exactly the same row subtraction. The error
is bounded by
\[
 C\delta\left(\int_0^\infty a(r)\dd r\right)
         \left(\int_0^\infty r^{\beta-1}a(r)\dd r\right)
 =\frac{C\delta}{\beta}Q_1(n)Q_\beta(n).
\]
One may first cut $n$ off near zero. The cutoffs have uniformly
bounded Lipschitz norms and converge in $C^\nu$ for $0<\nu<1$.
For fixed $\beta<2$ the integrands on the left of \eqref{A-oneside}
are then bounded near zero by $C x^{1-\beta}$. Passing to the limit
after dropping the nonpositive term proves \eqref{A-oneside}.

\subsection{A moment localized at the remaining minimum}

The two closed arcs incident to $B$ now have uniformly bounded
vorticity. The distance from $A$ to $B$ may still tend to zero.
Choose a radius and its logarithm by
\[
 d=\min\{1/64,\dist_\T(A,B)/16\},\qquad D=\log(e/d).
\]
In this subsection $d$ denotes this radius. In the coordinate $x$
based at $A$ set
\[
 W(x)=w(A+dx),\qquad U(x)=\frac{u(A+dx)-u(A)}d .
\]
For $|x|<4$ let $v$ agree with $W$ on the two arcs incident to $A$
and vanish elsewhere, and put $e_0=W-v$. The interval does not reach
$B$, so on either side the part retained in $v$ comes first and
\[
 xv(x)\le0,\qquad xe_0(x)\ge0,\qquad |e_0(x)|\le C .
\]
Take even smooth cutoffs $0\le\chi,\theta\le1$, nonincreasing on
the positive ray, with $\chi=1$ on $[-1/2,1/2]$ and supported in
$(-1,1)$, and $\theta=1$ on $[-2,2]$ and supported in $(-3,3)$.
Define
\[
 Q=d^{1-\beta}\int\chi(x)|v(x)|\,|x|^{-\beta}\dd x,\qquad
 Z=D+\log(2+Q).
\]
We shall prove three estimates, with constants independent of $\delta$,
\begin{align}
 |D'|&\le CE\sqrt Z,\label{A-diffe}\\
 Q'&\le C\delta Q^2+CE(1+\delta\sqrt Z)Q
           +C d^{1-\beta}E^2 Z^3,\label{A-diffq}\\
 q_A&\le C(d^{\beta-1}Q+EZ).\label{A-qest}
\end{align}
Derivatives involving the capped radius are taken almost everywhere.

\smallskip
\noindent\emph{The local mass.}
The trace at $B$ supplies a bound on the primitive near $A$ without
a loss of $\sqrt D$. Indeed $G(s)$ is bounded above for
$0<s<\dist_\T(A,B)$ and below for $-\dist_\T(A,B)<s<0$.
On each side of $B$ the first arc has bounded vorticity and the
next contributes with the opposite sign to the average of $-w$.
The mean square oscillation estimate after \eqref{A-trace} therefore
bounds the absolute value of the mean of $G$ on $(-d,d)$ by $CE$.
For if the mean were large and positive, its difference from $G$
would be large on the right half, and a large negative mean is
excluded by the left half. Doubling the interval a fixed number of
times preserves the bound.

Choose the nearest lift and put $a=(A-B)/d$, so $|a|\le64\pi$.
We have
\[
 \frac{f(A+dx)-f(B)}d=(a+x)G(d(a+x)).
\]
The homogeneous $H^{1/2}$ seminorm is invariant under dilation.
Combining it with the mean estimate gives an $H^{1/2}(-5,5)$
bound $CE$ for the last display. Differentiation and boundedness
of $e_0$ show that $W$ and $v$ have $H^{-1/2}(\R)$ norms at most
$CE$ after multiplication by any fixed smooth cutoff in $(-4,4)$.
For the velocity we use the Fourier average bound on $V$ instead.
It gives
\[
 \left\|\frac{u(A+d\,\cdot)-u(B)}d\right\|_{H^{1/2}(-5,5)}
 \la E\sqrt D .
\]

On each half of an annulus $r<|x|<2r$ inside $|x|<3$, a smooth
majorant supported on the same side of zero has $H^{1/2}$ norm
bounded independently of $r$ by scaling. Since $v$ has one sign
there, duality bounds its mass by $CE$. A fixed number of cutoffs
suffices for the outermost annuli. Put $\lambda=(2+Q)^{-2}$.
The mass on $|x|\le\lambda$ is at most
$\lambda^\beta d^{\beta-1}Q$. Summing the annuli outside this
interval, and using the moment directly on $|x|\le1/2$ for the
second estimate, gives
\begin{equation}\label{A-localmass}
 \int_{|x|<3}|v(x)|\dd x\le CE Z,\qquad
 \int_{|x|<3}\frac{|v(x)|}{|x|}\dd x\le C(d^{\beta-1}Q+E).
\end{equation}

\smallskip
\noindent\emph{Strain and relative velocity.}
Separate the line kernel from the rest of the strain by writing
\[
 q(A+dx)=H_\R(\theta W)(x)+g_f(x).
\]
For $|x|\le3/2$ we claim
\[
 |g_f'(x)|\le CE,\qquad |g_f(x)|\le CE\sqrt D .
\]
For the derivative, subtract the line pole of the cotangent and
integrate by parts against $f-f(B)$. On a physical annulus about $A$
of radius $l=2^j d$ the resulting kernel is $O(d/l^3)$, including
derivatives of smooth annular cutoffs. The subtraction removes the
pole for $|x|\le3/2$ since $\theta=1$ up to radius two. The transition
of $\theta$ costs the same bound with $l\asymp d$. Telescoping the
averages of $G$ from $d$ to a fixed multiple of $l$ gives
\[
 \frac d{l^3}\int_{\text{annulus}}|f-f(B)|\dd y
 \la E(1+j)2^{-j}.
\]
Indeed the annulus lies within $Cl$ of $B$ on the chosen lift and
$f(B+s)-f(B)=sG(s)$. The smooth part of the kernel is bounded using
\eqref{A-trace} on one period. Summing proves the derivative bound.
To bound the value, take a smooth average in $(-1,1)$ of the split
strain. For the first member use the local velocity estimate and
integration by parts, and for the line transform use the
$H^{-1/2}$ bound for $\theta W$. The derivative estimate then gives
the pointwise bound on $g_f$. At zero, $H_\R(\theta e_0)(0)\le0$
by the sign of $xe_0$. This proves \eqref{A-qest} by \eqref{A-localmass}.

Next average $(u(A+dx)-u(B))/d$ against a smooth probability density
supported on $|x|<\lambda$, obtained by dilation. Since this function
equals $(a+x)V(d(a+x))$, the physical averaging scale is $d\lambda$.
The Fourier bound in \eqref{A-trace} and the estimate following it
give an average of size $O(E\sqrt{\log(e/(d\lambda))})=O(E\sqrt Z)$.
To compare it with the value at zero, integrate the split strain
from $0$ to $x$. The part from $g_f$ costs $CE\lambda\sqrt D$.
The other kernel, apart from $1/\pi$, is the average in $x$ of
$\log(|x-y|/|y|)$. Its absolute value is bounded by
\[
 \begin{cases}
 C(1+|\log(|y|/\lambda)|),& |y|<2\lambda,\\
 C\lambda/|y|,& |y|\ge2\lambda .
 \end{cases}
\]
For $v$ the inner contribution is at most
$C\lambda^\beta d^{\beta-1}Q$, since $2\lambda\le1/2$,
and the outer one at most $C\lambda(d^{\beta-1}Q+E)$ by
\eqref{A-localmass}. For $e_0$ the cost is
$O(\lambda\log(e/\lambda))$. We conclude that
\[
 \frac{|u(A)-u(B)|}d+\|U\|_{H^{1/2}(-1,1)}\la E\sqrt Z .
\]
As $|d'|\le |u(A)-u(B)|/16$ almost everywhere, this proves
\eqref{A-diffe}.

\smallskip
\noindent\emph{Derivative of the moment.}
In physical coordinates the weight in $Q$ is the inverse $\beta$th
power of the distance to $A$, times the moving cutoff. Differentiating
there, then returning to $x$, gives
\begin{align*}
 d^{\beta-1}Q'
 &=\int\chi |v|\,|x|^{-\beta}
   \left(2q(A+dx)-\beta U(x)/x\right)\dd x\\
 &\quad+\int |v|\,|x|^{-\beta}\chi'(x)(U(x)-xd'/d)\dd x .
\end{align*}
The outer material endpoints have zero density, and the flux through
a deleted interval of radius $\eta$ at the center is
$O_t(\eta^{2-\beta})$. The second integral costs $CE^2 Z$ by
duality, using $|v|=-\sg(x)v$ on the support of $\chi'$.
The contribution of $g_f$ to the bracket in the first integral is
bounded by $CE(1+\delta\sqrt D)$, since its constant part has
coefficient $2-\beta$ and the derivative is $O(E)$.

Consider $x>0$ with $\chi(x)|v(x)|>0$. A positive source of
$\theta e_0$ lies at $y>x$. Its strain kernel on $[0,x]$ is negative
and decreasing, hence contributes nonpositively to the bracket.
For a unit of negative vorticity at $-s<0$, the bracket multiplied
by $\pi$ is
\[
 \beta\left(\frac1x\log(1+x/s)-\frac1{x+s}\right)
 -\frac{\delta}{x+s}.
\]
The expression in parentheses is nonnegative with primitive
$(s/x)\log(1+x/s)$ and integral one over $s>0$.
Thus the negative part of $\theta e_0$ contributes at most $C$.
The opposite retained side has positive vorticity, so its bracket
per unit mass is at most $\delta/(\pi(x+s))$. By
\eqref{A-localmass} it costs at most $C\delta(d^{\beta-1}Q+E)$.

On the same side let $n(x)=|v(x)|$ for $x>0$. Apply \eqref{A-oneside}
to $\chi n$. Since $Q_1(\chi n)\le Q_\beta(\chi n)\le d^{\beta-1}Q$,
the result is bounded above by $C\delta(d^{\beta-1}Q)^2$.
The remaining source $-(\theta-\chi)n$ is supported in $y\ge1/2$.
For $x<1/4$ its bracket is $O(E)$ by the mass estimate on fixed
annuli. For $x\ge1/4$ symmetrize the strain integral in $x,y\ge1/4$.
Its numerator
\[
 \chi(x)x^{-\beta}(\theta-\chi)(y)
 -\chi(y)y^{-\beta}(\theta-\chi)(x)
\]
is $O(|x-y|)$, so this integral costs $CE^2$. The velocity term
has a positive multiple of $\log(|x-y|/y)$ as kernel, and this is
nonpositive since $x\le1$ and $y\ge1/2$. The calculation on the
other side follows by reflecting and negating the vorticity.
Combining the estimates and multiplying by $d^{1-\beta}$ gives
\eqref{A-diffq}, using $d^{\beta-1}\le1$ and $Z\ge1$.

\subsection{Comparison on a terminal interval}

For any fixed $t_0<T$ the slope identity \eqref{A-flow} gives
$\delta Q(t_0)\to2s_A$ as $\delta\downarrow0$, since each side
contributes $s_A$ to this limit. Choose $K>4(1+2s_A)$.
As long as $\delta Q\le K$ on $[t_0,t]$, \eqref{A-diffe} gives
\[
 \sqrt{D(t)+\log(2+K/\delta)}
 \le\sqrt{D(t_0)+\log(2+K/\delta)}
      +C\int_{t_0}^t E\dd s .
\]
Squaring and subtracting the common logarithm yields
$D(t)\le C(t_0,K)+C\sqrt{\log(1/\delta)}$ for small $\delta$.
Consequently, uniformly on this interval,
\[
 \delta d^{1-\beta} Z^3
 \le C(t_0,K)\delta\exp\!\big(C\sqrt{\log(1/\delta)}\big)
                     (1+\log(1/\delta))^3=o(1).
\]

First take $t_0$ so close to $T$ that
$CK^2(T-t_0)+2CK\int_{t_0}^T E\dd s<K/4$ with the constant of
\eqref{A-diffq}. Then choose $\delta$ small enough that
$\delta Q(t_0)<K/4$ and $\delta\sqrt Z\le1$ under the assumed bound.
In \eqref{A-diffq} multiplied by $\delta$, the last term has integral
$o(1)$ by \eqref{A-PB}. Making this less than $K/4$ rules out a first
time when $\delta Q=K$. With this $\delta$ fixed, both $Q$ and $D$
are bounded up to $T$. Thus \eqref{A-qest} gives
$\int_{t_0}^T q_A^+\dd t<\infty$, contradicting $q_A\ge2/(T-t)$.

Both downward labels must therefore be active, proving
\eqref{A-necessary}. If the difference of the two minimum values
failed to take both strict signs on some terminal interval, one
material minimum would remain global there. Its strain would be
bounded by \cite[Lemma~9.1]{S3}, again contradicting
\eqref{A-necessary}. This proves Lemma~\ref{A-main}.\hfill$\square$\par

\section{Distortion at two simple minima}\label{A-improve}

We continue the proof of Corollary~\ref{A-global} under the assumption
$T<\infty$. The preceding argument has put the two minima on equal
terms. By Lemma~\ref{A-main}, $Q=q_z\ge 2/T$ at each $z\in Z_-$
throughout $[0,T)$. This has two advantages. The backward estimate
\eqref{B-back} holds on the whole interval with no correction term,
and the conserved slopes provide two strips of opposite signs at
each minimum. It will be important that the strips belong to $w$
itself.

\subsection{The ordered integral for the vorticity}

Take $v=w$ in~\eqref{B-pair}. Thus $p=w_+$, $n=(-w)_+$,
$M=1+\int_\T|w|$ and both signs have mass $(M-1)/2$. By
Lemma~\ref{B-ordered},
\begin{equation}\label{A-pair}
 \calE'+\frac2\pi\mathcal B\le\sum_{z\in Z_-}\frac{s_z^2}6 q_z,
 \qquad M^3\la D:=1+\mathcal B .
\end{equation}
There are no changes of profile. Use $\sH,\F,Y,R$ from
\eqref{B-running}, starting at time zero. Fix $t<T$, and write
$R=R(t)$ and $L=\log(eR)$ throughout $[0,t]$. We may take $R$
large. Lemma~\ref{B-budget} applies at every time. In particular
\begin{align}
 W+\|w_x\|_1&\la\sqrt{MY},\qquad
 \|q\|_\infty\la(1+W)L,\qquad W=\|w\|_\infty,\label{A-element}\\
 |w(z+x)|&\la R|x|,\qquad
 |q(z+x)-q_z|\la R|x|\log(e/|x|)\quad(0<|x|\le1/4).
 \label{A-mod}
\end{align}

Call a radius $h$ admissible at a downward crossing if both adjacent
arcs have length at least $h$ and $|w(z\pm x)|\asymp x$ for
$0<x<h$, with comparison constants fixed by the initial data and
$T$. At time $s\le t$ such a radius is
\begin{equation}\label{A-oldh}
 h_0=\frac{cQ(s)}{RL^2}.
\end{equation}
Here and below $c>0$ can be chosen sufficiently small depending
on the initial profile and $T$. Indeed, $Q\la R$ by integrating
the Hilbert kernel at $z$, so $h_0<1/64$. For a particle ending
at distance $r\le h_0$, the argument following~\eqref{B-oldh}
bounds its earlier distance by $2r/(1+(s-v)Q(s)/2)^2$ at time
$v$. The integrated error in either the pointwise or the average
strain is bounded by
\[
 \frac{CRr}{Q(s)}\log(e/r)\le C\sqrt{r/h_0}.
\]
The first expression is uniformly small for small $c$, since
$Q(s)\ge2/T$. Taking the difference of the two logarithmic
derivatives, those of the Jacobian and of the distance, and
using Taylor's formula at the initial zero, gives
\[
 w(s,z+x)=-s_z x+O\big(|x|\sqrt{|x|/h_0}\big)\qquad (|x|\le h_0).
\]
We may decrease $c$ so that the error is at most
$s_z|x|/2$ at both zeros. This proves admissibility.

Write $E_>$ for the integral in~\eqref{B-pair} restricted to
$r\ge R^{-4}$, without subtraction. For $r<R^{-4}$ the triangle
of pairs straddling a downward crossing contributes
$s_z^2 r^3/6+O(r^3\sqrt{r/h_0})$ before multiplication by $r^{-4}$.
Since $h_0\gtrsim R^{-1}L^{-2}$, the triangles are disjoint and
$\calE\ge E_>-CL$. The part of $E_>$ between $2\pi$ and $4\pi$
controls $(M-1)^2$. Integration of~\eqref{A-pair} now gives
\begin{equation}\label{A-Dq}
 \sup_{s\le t}(E_>(s)+M(s)^2)+\int_0^t(D+M^3)\dd s
 \la L+\sum_{z\in Z_-}\int_0^t q_z\dd s .
\end{equation}

For $h_0\le h\le l\le2$ with $h$ admissible, put
$m_z(l)=\int_{z-l}^z p+\int_z^{z+l}n$. We claim that
\begin{equation}\label{A-tube}
 m_z(l)\la L\,l^{5/2}\sqrt D/h .
\end{equation}
For example, test the negative mass on the right against the
positive strip at distances $[h/2,h]$ on the left. The strip
has mass at least $ch^2$. For $x$ in it, $G_x$ from~\eqref{B-pair}
vanishes below radius $h/2$ and bounds the negative mass divided
by $(4l)^{5/2}$ from below at radii $[2l,4l]$. Compare the
averages at these scales in $O(L)$ steps as in~\eqref{B-tube}.
Reflection and negation give the other half of the bound.

When $Q$ exceeds a sufficiently large multiple of $M$, the
annulus argument following~\eqref{B-tube2} gives
$m_z(l)\gtrsim Ql/L$ for some $h_0\le l\la M/Q$. Indeed the
lower cutoff there is $c_1 Q/R>h_0$, and the upper cutoff is
$C_1M/Q$. Hence $Q^7\la R^2M^3L^8D$. Including smaller $Q$ gives
\[
 Q\la M+R^{2/7}L^C M^{3/7}D^{1/7}.
\]
With $S=1+\int_0^t(D+M^3)$, H\"older's inequality in~\eqref{A-Dq}
gives $S\la L+S^{1/3}+R^{2/7}L^C S^{2/7}$. Thus
\begin{align}
 \sup_{s\le t}E_>(s)+\int_0^t(D+M^3)\dd s&\la R^{2/5}L^C,
 \label{A-sumd}\\
 \sum_{z\in Z_-}\int_0^t q_z\dd s&\la R^{2/5}L^C.
 \label{A-downq}
\end{align}
Substitution in~\eqref{A-Dq} and the $H^3$ estimate at the end of
Section~\ref{sec:B4} give
\begin{equation}\label{A-sumM}
 \sup_{s\le t}M(s)\la R^{1/5}L^C,\qquad
 \sup_{s\le t}\log\sH(s)+\int_0^t\|q\|_\infty\dd s
 \la R^{17/30}L^C .
\end{equation}

\subsection{The cost of equal signs across a minimum}

Use signed moments only at the two upward crossings. With $D_b$
as in Lemma~\ref{B-fisher}, put
\[
 U=\sum_{b\in Z_+} B_b,\qquad V=1+\sum_{b\in Z_+}D_b,\qquad
 \mathcal A=\frac8\pi\sum_{z\in Z_-}\int_0^\infty\!\!\int_0^\infty
 \frac{[w(z+r)w(z-v)]_+}{(r+v)^3}\dd r\dd v .
\]
There are no omitted arcs. Since $-\sum_{z\in Z_-} I_z\le\mathcal A$,
the exact balance laws and~\eqref{B-strict} give
\begin{equation}\label{A-dissf}
 (\F-\tfrac34 U)' +c_0(V-1)\le\mathcal A+C\|q\|_\infty .
\end{equation}
We record the two estimates at an upward crossing $b$ that
follow from~\eqref{B-hardy} and~\eqref{B-upprimitive},
\begin{align}
 |B_b|&\le\F+C(1+\log\sH+M),\label{A-hardy}\\
 \left|\int_0^y w(b\pm v)\dd v\right|&\la L\sqrt V\,y^{3/2}
 \qquad(0<y\le1).\label{A-upprimitive}
\end{align}
Both estimates use just the indicated center. At a downward
crossing put $P=P_z$, $\Pi=1+P$. The proof of~\eqref{B-qpressure}
now uses~\eqref{A-sumd}, the pointwise estimate for $Q$ above and
$(1/Q)'=P/Q^2-1/2$. Since $Q\ge2/T$, it gives
\begin{equation}\label{A-qpressure}
 \int_0^t Q^{7/2}\dd s\la R^{7/5}L^C,\qquad
 \int_0^t \Pi\dd s\la R^{4/5}L^C,\qquad
 \int_0^t \Pi/Q^2\dd s\la 1 .
\end{equation}
The pressure trace estimate~\eqref{B-pmass} reads
\begin{equation}\label{A-pmass}
 \int_{z-l}^{z+l}|w|\la L^C l\sqrt\Pi,\qquad 0<l\le1 .
\end{equation}

In $\mathcal A$, separations above one cost $O(M^2)$ by periodicity.
On a dyadic shell $l/2<\max(r,v)\le l\le1$, two negative points
require the entire positive arc to the left of $z$ to fit within
distance $l$. Thus $l\ge h$ for every admissible $h$. Bound the
right mass by~\eqref{A-tube} and both masses by~\eqref{A-pmass}.
For two positive points interchange left and right. The cost per
shell is at most
\begin{equation}\label{A-minshell}
 CL^C\min\{\Pi/l,\ \sqrt{\Pi D}\sqrt l/h\}.
\end{equation}
There are $O(L)$ contributing shells since $l\ge h_0$. With
$h=h_0$, Cauchy--Schwarz and~\eqref{A-qpressure} bound the time
integral on each shell by
\[
 CL^C\min\{R^{4/5}/l,\ R^{6/5}\sqrt l\}\la R^{16/15}L^C .
\]
Using~\eqref{A-hardy} at the endpoints in~\eqref{A-dissf} now gives
\begin{equation}\label{A-rough}
 \int_0^t V\dd s\la R^{16/15}L^C .
\end{equation}
This power exceeds one. To improve it we need to know how far
the two linear strips extend at times when the pressure is large.

\subsection{The strain on the two incident arcs}

Fix a downward zero $z$ and write $b<z<d$ for the adjacent
upward zeros on the lift, interchanging their names locally if
necessary. In Section~\ref{sec:B6} we estimated the mass close
to an active zero by a logarithmic primitive at that zero. Here
$V$ contains only the two upward zeros. They control the exterior
of $[b,d]$. Inside, the signs on the two arcs allow us to use
\eqref{A-tube} both near the poles of the Hilbert kernel and
farther away. We keep the dependence on $D$ at every scale.

With $Q=q_z$, for $z+x\in[b,d]$ and $0<r=|x|\le1/8$ we claim
\begin{equation}\label{A-newmod}
 |q(z+x)-Q|\la L^C\left(
 \sqrt{rV}+\frac{R D^{1/4}r^{5/4}}{\sqrt Q}
 +\frac{R\sqrt D\,r}{Q}+R^{-1}\right).
\end{equation}
For $r<R^{-4}$ this follows from \eqref{A-mod}. Otherwise write
the transform difference on the lift, with kernel
\[
 \frac1\pi\left(\frac1{z+x-y}-\frac1{z-y}\right).
\]
On either exterior ray, let $a$ be the distance from $y$ to the
nearer endpoint of $[b,d]$. The two denominators in absolute
value are at least $a$ and $a+r$, in some order. Thus the kernel
is $O(\min(a^{-1},ra^{-2}))$, even when $z+x$ is an endpoint.
On $l/2<a\le l\le1$, the absolute mass estimate
\eqref{B-upprimitive} at that endpoint gives a bound
$CL\sqrt V\min(\sqrt l,r/\sqrt l)$ for the integral. The dyadic
sum is $O(L\sqrt{rV})$. The rest of the rays cost $O(Mr)$ by
periodicity, which satisfies the same bound.

On the line let $\phi$ agree with $w$ on $[b,d]$ and vanish
elsewhere. It is continuous at the endpoints, and
$\|\phi'\|_2\la R$ by \eqref{B-element}. Since $\phi$ is positive
on $(b,z)$ and negative on $(z,d)$, \eqref{A-oldh} and
\eqref{A-tube} give
\[
 \int_{|y-z|\le l}|\phi(y)|\dd y
 \la
 \begin{cases}
 l^2,&0<l<h_0,\\
 L^C l^{5/2}\sqrt D/h_0,
       &h_0\le l\le2.
 \end{cases}
\]
If $3r<h_0$, then $|\phi|\la r$ on $|y-z|\le3r$. Otherwise
integrate $|\phi'|$ from $z$, using Cauchy--Schwarz against the
Fisher density off the deleted strips and the bounded derivative
on the strips. The mass bound at $3r$ gives
\[
 \sup_{|y-z|\le3r}|\phi(y)|
 \la r+L^C\left(Rr^{5/2}\sqrt D/h_0\right)^{1/2}
 \la r+L^C R D^{1/4}r^{5/4}/\sqrt Q .
\]
As in the proof of \eqref{B-upmod}, the two transforms on this
region cost at most $CL$ times the supremum plus $O(R^{-2})$,
by subtraction within $R^{-6}$ of each pole.

On $l\le |y-z|\le 2l$ with $3r\le l\le1$, the kernel is
$O(r/l^2)$. The shells with $2l<h_0$ cost $O(r)$ each, and
there are at most $O(L)$ of them. On the others, the factor
$l^{5/2}$ in the mass estimate leaves a summable power of $l$.
Their total contribution is bounded by
\[
 CL^C \frac{r\sqrt D}{h_0}\sum_{l\le1}\sqrt l
 \la L^C\frac{R\sqrt D\,r}{Q},
\]
where the sum is dyadic. Since $Q\la R$ and $D\ge1$, the same
bound absorbs the smaller shells. The remaining tail costs
$O(Mr)$. This proves \eqref{A-newmod} on the closed interval.

\subsection{Persistence of the slope and the pressure integral}

Both interior terms in \eqref{A-newmod} use the ordered interaction
$D$, whose time integral has a better bound than the one presently
available for $V$. We keep the two averages separate. Extend
$V,D$ by zero off $[0,t]$ and set, for $g=V,D$,
\[
 g_*(s)=1+\sup_{\ell\ge1/Q(s)}
              \frac1\ell\int_{s-\ell}^s g(v)\dd v .
\]
With all quantities on the right evaluated at $s$, put
\begin{equation}\label{A-newh}
 h_1=cL^{-K}\min\left\{1,\frac{Q^2}{V_*},
       \frac{Q^{6/5}}{R^{4/5}D_*^{1/5}},\frac{Q^2}{R\sqrt{D_*}}\right\},
 \qquad h=\max(h_0,h_1).
\end{equation}
Choose $c$ small enough that $2h_1<1/8$ and that on this initial
radius about either downward zero $z_0$ we have
$|w_0(z_0+\xi)|\asymp|\xi|$. We also take $2h_1$ smaller
than half the least initial spacing. We claim that $h$ is
admissible for a sufficiently large fixed $K$.

Suppose $h_1>h_0$. Follow a particle in $[b,d]$ ending at distance
$0<r_s\le h_1$ from $z(s)$, allowing either endpoint as a particle.
Its segment to $z$ stays in the two material arcs at every earlier
time. Let $r_v$ be its distance at time $v$ and put
$U_v=1+(s-v)Q(s)/2$. The mean-zero Riccati inequality gives
$Q(v)\ge Q(s)/U_v$. As long as $r_v\le 2r_s/U_v^2$ backwards
from $s$, the time integral of the largest strain difference from
the zero on the segment is bounded by
\begin{equation}\label{A-distortion}
 CL^C\left(\frac{\sqrt{h_1V_*}}Q+
    \frac{R D_*^{1/4}h_1^{5/4}}{Q^{3/2}}+
    \frac{R\sqrt{D_*}h_1}{Q^2}+R^{-1}\right).
\end{equation}
Indeed, on $j\le U_v<2j$ with $j$ dyadic, the first three
terms of \eqref{A-newmod} are bounded, apart from $CL^C$, by
\[
 \frac{\sqrt{h_1V(v)}}j,\qquad
 \frac{R D(v)^{1/4} h_1^{5/4}}{j^2\sqrt Q},\qquad
 \frac{R\sqrt{D(v)} h_1}{jQ}.
\]
The range lies in $[s-4j/Q,s]$. Applying H\"older there as in
Section~\ref{sec:B6} and summing $O(L)$ ranges gives
\eqref{A-distortion}. By \eqref{A-newh} the first three terms
in parentheses are $O(L^{-K/2})$, $O(L^{-5K/4})$ and $O(L^{-K})$.
Choose $K$ first and then $R$ large so that the integral is
less than $\log(3/2)$.

Since $(\log r_v)'$ is the mean strain on the segment and
$\int_v^s Q(\theta)\dd\theta\ge2\log U_v$, this improves the
factor two to $3/2$. The estimate thus holds down to $v=0$.
In particular $r_0\le2h_1$, ruling out either neighboring zero
as the chosen particle. Both incident arcs therefore extend
beyond $h_1$. For every particle in this radius, the pointwise
and mean strains each differ from $Q(v)$ by less than
$\log(3/2)$ in time-integrated absolute value. It follows that
$J(s,\alpha)\asymp r_s/r_0$ for its initial label $\alpha$.
By \eqref{B-flow},
\[
 \frac{|w(s,X(s,\alpha))|}{r_s}
 \asymp\frac{|w_0(\alpha)|}{r_0}\asymp1 .
\]
This proves admissibility.

We next show that at each downward zero
\begin{equation}\label{A-pay}
 \int_0^t\frac{\Pi}{h}\dd s\la R^{6/5}L^C,\qquad \Pi=1+P_z .
\end{equation}
Use the grid of Section~\ref{sec:B6} on each nonempty dyadic
band $E_A=\{s\in[0,t]:A\le Q(s)<2A\}$, with full cells of length
$1/(8A)$ meeting the band. Here $1/T\le A\la R$ since $Q\ge2/T$.
The proofs of \eqref{B-cellpressure}--\eqref{B-cellnumber}
apply with $(1/Q)'\ge-1/2$ and \eqref{A-qpressure}. Indeed the
strain stays below $4A$ for the rest of a cell after its first
visit to the band, and is at least $A/2$ for a cell length before
a visit, as far back as time zero. The cells with $A\le2Q(0)$
have bounded total length, with a constant depending on $T$ and
the initial strain. The overlap estimate for the enlarged cells
applies to either nonnegative function $g$. Thus, writing
$S_A=\sum_I|I|$ and $g_I=\sup_{I\cap E_A}g_*$, we have
$\int_{I\cap E_A}\Pi\dd s\la A$ and
\begin{align}
 \sum_I |I|g_I&\la L\left(1+\int_0^t g\dd s\right)
                    \qquad(g=V,D),\label{A-cellbound}\\
 A^{7/2} S_A&\la R^{7/5}L^C,\qquad A S_A\la R^{2/5}L^C .
                    \label{A-cellnumber}
\end{align}
The last inequality follows by interpolation with $S_A\la1$.

Bound $1/h$ by $CL^K$ times the sum of the four reciprocals
in \eqref{A-newh}. Against $\Pi\dd s$ the constant costs
$O(R^{4/5}L^C)$ by \eqref{A-qpressure}. The term $V_*/Q^2$ costs
at most $C\sum_I|I|V_I\la R^{16/15}L^C$ on one band by
\eqref{A-cellbound} and \eqref{A-rough}. The two terms involving
$D_*$ give the same power of $R$. For the contribution of the
outer shells, the bound on $\Pi$ in a cell and Cauchy--Schwarz give
\[
 R\int_{E_A}\frac{\Pi\sqrt{D_*}}{Q^2}\dd s
 \la R\sum_I |I|\sqrt{D_I}
 \le R S_A^{1/2}\left(\sum_I |I|D_I\right)^{1/2}
 \la R^{6/5}L^C
\]
by \eqref{A-cellbound} and \eqref{A-sumd}. For the contribution
near the pole we use \eqref{A-cellnumber} as well,
\begin{align*}
 R^{4/5}\int_{E_A}\frac{\Pi D_*^{1/5}}{Q^{6/5}}\dd s
 &\la R^{4/5} A^{4/5}\sum_I |I|D_I^{1/5}\\
 &\le R^{4/5}\left(\sum_I |I|D_I\right)^{1/5}(A S_A)^{4/5}\\
 &\la L^C R^{4/5+2/25+8/25}=L^C R^{6/5}.
\end{align*}
Summation over the $O(L)$ bands proves \eqref{A-pay}.

Finally the geometric mean with powers $1/3,2/3$ in
\eqref{A-minshell} bounds each contributing shell by
$CL^C(\Pi/h)^{2/3}D^{1/3}$. There are only $O(L)$ such shells,
and the tail has time integral $O(R^{4/15}L^C)$ by
\eqref{A-sumd}. H\"older and \eqref{A-pay} give
\begin{equation}\label{A-smallA}
 \int_0^t\mathcal A\dd s\la R^{14/15}L^C,\qquad
 \frac{14}{15}=\frac23\cdot\frac65+\frac13\cdot\frac25 .
\end{equation}
Integrate \eqref{A-dissf} up to any $s\le t$ and use
\eqref{A-sumM} for the strain integral. Since
$\F-\tfrac34 U\ge-CR$ by \eqref{A-hardy}, we obtain
\begin{equation}\label{A-smallU}
 \sup_{s\le t}(\F-\tfrac34 U)(s)\la R^{14/15}L^C,\qquad
 \int_0^t V\dd s\la R .
\end{equation}

\section{Cancellation at three consecutive crossings}\label{A-last}

Write $b,d$ for the two upward crossings. Applying \eqref{A-hardy}
separately to the terms of $U=B_b+B_d$ counts $\F$ twice.
We shall see that $U$ can exceed $\F$ by a substantial fraction
of $R$ only when the two crossings are close. In that case we
can halve the coefficient of $U$ and use the cancellation
in \eqref{threeweights}.

\subsection{The separation of the upward crossings}

Let $\lambda=\dist_\T(b,d)$. We have two bounds with coefficient
one on $\F$,
\begin{align}
 U&\le \F+C(1+\log\sH+M)+CM\lambda^{-2},\label{A-dual1}\\
 U&\le \F+C(1+\log\sH+M)+CL^C\sqrt{V/\lambda}.\label{A-dual2}
\end{align}
Indeed, keep first the part of each moment on the two arcs
incident to its center. Each of the four sign arcs occurs exactly
once. By the one-arc Hardy estimate preceding \eqref{B-hardy},
their combined finite part is at most $\F+C(1+\log\sH)$. The
coefficient one follows on each arc from
$I\le C+\sqrt{IE}\le C+(I+E)/2$, with $I$ the truncated
inverse-square moment and $E$ the corresponding Fisher integral.
On either ray from an upward crossing, the integrand changes sign
at the first downward crossing. It can become positive again only
after the next upward crossing, at distance at least $\lambda$.
Bounding these further contributions by mass on successive periods
gives \eqref{A-dual1}.

For \eqref{A-dual2} keep only distances below
$\rho=\min(\lambda/2,1/2)$. Any positive contribution there is
still on an incident arc, so the same Hardy bound applies.
To estimate the signed remainder from a center $\beta=b,d$, set
$A_\pm(y)=\int_0^y w(\beta\pm v)\dd v$. By \eqref{A-upprimitive},
\[
 \left|\int_\rho^1\frac{w(\beta\pm r)}{r^2}\dd r\right|
 \le |A_\pm(1)|+\rho^{-2}|A_\pm(\rho)|
       +2\int_\rho^1\frac{|A_\pm(r)|}{r^3}\dd r
 \la L\sqrt{V/\rho}.
\]
The tail beyond one costs $CM$. Since $\lambda\le\pi$, this proves
the second bound.

Under our hypothesis $T<\infty$, the running maximum $R(t)$
in \eqref{B-running} must be unbounded by continuation
and Lemma~\ref{B-budget}. Taylor subtraction at the four simple
zeros gives continuity of $\F$ on every compact interval of
smooth existence. Take $t<T$ to be the first time $Y$ reaches
a large value $R$, so $R=R(t)$. All estimates below use this
fixed $R$ and $L=\log(eR)$. By \eqref{A-sumM},
\[
 \F(t)=R-o(R),\qquad \sup_{s\le t}(M(s)+\log\sH(s))=o(R).
\]
The errors are uniform as $R$ tends to infinity, with the initial
data and $T$ fixed. Set $\eta=1/100$ and take $t_0$ to be the
last time before $t$ at which $\F(t_0)=\eta R$.

Throughout $[t_0,t]$, \eqref{A-smallU} gives
$U-\F\ge\F/3-o(R)\ge\eta R/4$ for large $R$.
Using \eqref{A-dual1} and \eqref{A-dual2} in turn and then
integrating the second estimate with $\int_0^t V\dd s\la R$ gives
\begin{equation}\label{A-high}
 \lambda^2\la M/R,\qquad R^2\lambda\la L^C V,\qquad
 \int_{t_0}^t R\lambda\dd s\la L^C .
\end{equation}
In particular $\lambda=o(1)$ throughout this interval.
The shorter arc cannot switch from one side to the other, since
that would require $\lambda=\pi$. Interchanging the names of $b$
and $d$ if necessary, write $b<z<d$ on the lift, where $z$ is
the intervening downward crossing and $d-b=\lambda$.
On this lift write
\[
 B=(b,z),\qquad C=(z,d),\qquad
 m_B=\int_B p,\qquad m_C=\int_C n,\qquad m_*=m_B+m_C ,
\]
where $p=w_+$ and $n=(-w)_+$. Thus $m_*$ is the absolute mass
on the shorter arc.

Put $Q=q_z$ and $\Pi=1+P_z$. By \eqref{A-necessary} and
\eqref{A-oldh}, $\lambda\ge2h_0\gtrsim R^{-1}L^{-2}$. Both
arcs lie within distance $\lambda$ of $z$. Applying \eqref{A-mod}
and \eqref{A-pmass} there and using the formula for $h_0$ gives
\begin{equation}\label{A-short}
 m_*\la R\lambda^2,\qquad m_*\la L^C\lambda\sqrt\Pi,\qquad
 2/T\le Q\la RL^2\lambda .
\end{equation}
The zero $z$ is fixed in label space. Hence we can integrate
\eqref{B-ric} with zero mean at this same label to obtain
\begin{equation}\label{A-pay2}
 \int_{t_0}^t\frac{\Pi}{Q}\dd s
 =\int_{t_0}^t\left(\frac1Q+\frac Q2\right)\dd s
     +\log\frac{Q(t_0)}{Q(t)}
 \la L^C .
\end{equation}
Here \eqref{A-high} controls the integral of $Q$, and
\eqref{A-short} bounds the endpoint term from above by $O(L)$.

\subsection{Changing the coefficient of the moment}

On $[t_0,t]$ consider $\mathcal W=\F-\tfrac38 U$.
Even with both moments estimated separately, \eqref{A-hardy}
gives $|U|\le2\F+o(R)$. Thus
\begin{equation}\label{A-rise}
 \mathcal W(t)-\mathcal W(t_0)
 \ge \tfrac14\F(t)-\tfrac74\F(t_0)-o(R)\ge R/5 .
\end{equation}
At an upward crossing $\beta$ the corresponding term in the
derivative is bounded using just half of \eqref{B-strict},
\[
 I_\beta-\tfrac38 J_\beta^{\rm m}
 =\tfrac12 I_\beta+\tfrac12(I_\beta-\tfrac34 J_\beta^{\rm m})
 \le\tfrac12 I_\beta .
\]
Lemma~\ref{B-fisher} therefore gives
\begin{equation}\label{A-half}
 \mathcal W'\le C\|q\|_\infty
     +\tfrac12\sum_{\beta\in Z_+}I_\beta-\sum_{\alpha\in Z_-}I_\alpha .
\end{equation}

For equal signs the upward terms are nonpositive and the downward
terms contribute at most $\mathcal A$. Pairs at distance at least
one cost $CM^2$ in absolute value by summation over the periods
on both rays. For the remaining opposite signs, unfold the two sums
in \eqref{A-half} together. A pair $x<y$ with $y-x<1$, with $x$
taken modulo the period, contributes
\[
 \frac8\pi\frac{|w(x)w(y)|}{(y-x)^3}
 \left(\tfrac12 N_+(x,y)-N_-(x,y)\right),
\]
where $N_\pm$ count the lifted crossings of the indicated
orientations in $(x,y)$. There are either one or three crossings.
For three, the two possible weights are exactly those of
\eqref{threeweights}, zero and $-3/2$.

Only a single upward crossing can therefore give a positive term.
For a pair crossing $b$ alone, $y$ belongs to $B$. For one crossing
$d$ alone, $x$ belongs to $C$. In either case one of the two masses
is bounded by $m_*$. Both points are within $l$ of the crossing
when $l/2<y-x\le l$. Each mass is also $O(Rl^2)$ by
\eqref{A-mod} for $l\le1/4$ and by $M\la R$ for $1/4<l\le1$.
The cost on this shell is at most
\[
 C l^{-3}(Rl^2)\min(Rl^2,m_*)
 = C\min(R^2l,Rm_*/l).
\]
Summing dyadically on either side of $l=\sqrt{m_*/R}$ gives
\begin{equation}\label{A-lastbound}
 \mathcal W'\le C\big(\|q\|_\infty+\mathcal A+M^2\big)
      +C R^{3/2}\sqrt{m_*}.
\end{equation}

\subsection{The mass on the shorter arc}

The first bound of \eqref{A-short} gives
$R^{3/2}\sqrt{m_*}\la R^2\lambda$. By \eqref{A-high} the
integral of this last expression is $O(RL^C)$. We need a gain
of a positive power of $R$. Fix $\epsilon=1/40$.

Where $m_*\le R^{1-\epsilon}\lambda^2$, the integrand gains the
factor $R^{-\epsilon/2}$ directly, so its integral is
$O(R^{1-\epsilon/2}L^C)$. Where $m_*>R^{1-\epsilon}\lambda^2$
but $Q\le R^{1-3\epsilon}\lambda$, the pressure bound in
\eqref{A-short} gives
\[
 \frac{\Pi}{Q}\gtrsim L^{-C}\frac{m_*^2}{\lambda^2 Q}
 \gtrsim L^{-C}R^{1+\epsilon}\lambda .
\]
Thus \eqref{A-pay2} bounds the integral there by
$CR^{1-\epsilon}L^C$.

It remains to consider the times when both
$m_*>R^{1-\epsilon}\lambda^2$ and $Q>R^{1-3\epsilon}\lambda$.
The linear bounds on each side of $z$ up to the radius
\eqref{A-oldh} now give
\[
 \min(m_B,m_C)\gtrsim h_0^2
 \gtrsim L^{-4}R^{-6\epsilon}\lambda^2 .
\]
The order of $B$ and $C$ is the order measured by the integral
in \eqref{B-pair}. We claim that
\begin{equation}\label{A-pairhigh}
 D\gtrsim L^{-C}\lambda^{-5}m_Bm_C(m_B+m_C).
\end{equation}
Discard from $B$ strips of width $R^{-4}$ at its endpoints.
Their total mass is $O(R^{-7})$ by \eqref{A-mod}, less than half
of $m_B$ since $h_0\gtrsim R^{-1}L^{-2}$. For every remaining
$x\in B$,
\[
 G_x(\log r)=0\quad (r<R^{-4}),\qquad
 G_x(\log r)\ge\frac{m_C}{(4\lambda)^{5/2}}
                 \quad (2\lambda\le r\le4\lambda).
\]
Compare the averages on successive log intervals of length
$\log 2$, halving the radius until the entire interval lies below
$R^{-4}$. Each difference is bounded by $C\sqrt{\D(G_x)}$ and
there are $O(L)$ steps. Squaring and integrating with weight
$p(x)$ gives a lower bound $cL^{-2}\lambda^{-5}m_Bm_C^2$ for
$\int_\T p(x)\D(G_x)\dd x$. Discarding the same strips from $C$
and using $F_y$ gives the term with $m_Cm_B^2$, proving
\eqref{A-pairhigh}.

As $\max(m_B,m_C)\ge m_*/2$, these lower bounds imply
\[
 D\gtrsim L^{-C}\lambda^{-5}
       (R^{-6\epsilon}\lambda^2)(R^{1-\epsilon}\lambda^2)^2
   =L^{-C}R^{2-8\epsilon}\lambda .
\]
Hence the integral of $R^2\lambda$ on this last set is at most
$CL^C R^{8\epsilon+2/5}$ by \eqref{A-sumd}.
All three exponents are strictly below one. We conclude that
\[
 \int_{t_0}^t R^{3/2}\sqrt{m_*}\dd s=o(R).
\]

Finally \eqref{A-smallA}, \eqref{A-sumM} and \eqref{A-sumd}
give, by H\"older,
\[
 \int_0^t\big(\mathcal A+\|q\|_\infty+M^2\big)\dd s
 \la L^C\big(R^{14/15}+R^{17/30}+R^{4/15}\big)=o(R).
\]
Integration of \eqref{A-lastbound} now contradicts \eqref{A-rise}.
Thus the forward lifespan is infinite. Persistence of smoothness
and the symmetry $(w,u)(t,x)\mapsto(-w,-u)(-t,x)$ give the
assertion in both time directions, completing the second proof
of Corollary~\ref{A-global}. \hfill$\square$\par

\section{Approximation when zeros accumulate}\label{scope}

The family~\eqref{degeneration} loses its simple slopes without
losing the estimate. A different phenomenon occurs for the smooth
periodic function
\[
 w_0(x)=e^{-1/\sin^2 x}\sin(1/\sin x)
 \quad(\sin x\ne0),\qquad w_0(x)=0\quad(\sin x=0).
\]
Every derivative vanishes at $0$ and $\pi$, and every neighborhood
of either point contains infinitely many crossings. For instance,
the zeros with $\sin x=1/(k\pi)$ in the first quadrant approach
zero as $k\to\infty$. For any prescribed number of alternating signs,
every sufficiently close uniform approximation must reproduce that
many alternations.

It is worth distinguishing the number of zeros one has to estimate
from the number at which a singularity would have to be detected.
For an initial zero $\alpha$ write $a(t)=X(t,\alpha)$ and put
\[
 A_\alpha(t)=\sup_{0<|x|\le\pi}\frac1{x^2}
       \left(\int_0^x w(t,a(t)+y)\dd y\right)_+ .
\]
The integral is oriented. For unrestricted zero sets the first
note in~\cite{Notes} gives as necessary conditions for breakdown
at $T$ that a single fixed label satisfy both
\[
 q(t,a(t))\ge (T-t)^{-1}\quad\text{near }T,\qquad
 \limsup_{t\uparrow T}(T-t)\int_0^t A_\alpha(s)^2\dd s>0 .
\]
For two weak sign arcs and nonzero mean the second note gives
$\liminf_{t\uparrow T}b(t)/\sqrt{T-t}=0$, where $b$ is the
length of the arc of sign opposite to the mean. These conditions
are independent of the argument here. A test at a single label
still involves the vorticity on intervals meeting other zeros.

For trigonometric approximations, the integral in time of the maximum absolute vorticity suffices to decide continuation.

\begin{prop}\label{uniform}
Let $w_0\in C^\infty(\T;\R)$, $T>0$, and let $p_n$ be any sequence
of real trigonometric polynomials converging to $w_0$ in $H^3$.
Write $v_n$ for the global solutions with data $p_n$. The solution
with data $w_0$ extends smoothly past $T$ if and only if
\begin{equation}\label{approx}
 \liminf_{n\to\infty}\int_0^T\|v_n(s)\|_\infty\dd s<\infty .
\end{equation}
If the solution extends, the integrals converge to $\int_0^T\|w(s)\|_\infty\dd s$, where $w$ is the solution from $w_0$.
\end{prop}

\begin{proof}
Corollary~\ref{analytic} supplies the solutions $v_n$. For any
smooth solution $v$ put $G_v=\log(K+\|v\|_{H^3})$ with $K\ge e$.
The differential inequality and Hilbert transform estimate at the
end of Section~\ref{sec:B4} give
\[
 G_v'\le C(1+\|v\|_\infty)G_v .
\]
Consequently~\eqref{approx} bounds $\|v_n\|_{H^3}$ uniformly on
$[0,T]$ along a subsequence.

To pass this bound to the limit let $w$ be the solution from $w_0$
and denote its maximal forward time by $T_*$. Write $u_n$ for the
velocity of $v_n$ and $e_n=v_n-w$. On any common smooth interval,
\[
 (\partial_t+u_n\partial_x)e_n
 =(Hv_n)e_n+wHe_n-(u_n-u)w_x .
\]
The zero-mean velocity normalization gives
$\|u_n-u\|_\infty\la\|e_n\|_2$. Taking the $L^2$ energy thus yields
\[
 \frac{d}{dt}\|e_n\|_2^2
 \la \big(\|v_n\|_{H^3}+\|w\|_{H^3}\big)\|e_n\|_2^2 .
\]
For each $s\le T$ with $s<T_*$, the subsequence converges to
$w(s)$ in $L^2$. Weak lower semicontinuity gives the same uniform
$H^3$ bound for $w(s)$, independent of $s$. Hence $T_*>T$.

Conversely, suppose $T_*>T$ and set
$B=1+\sup_{[0,T]}\|w\|_\infty$. Up to the first time at which
$\|v_n\|_\infty=B$, the bound for $G_{v_n}$ gives a common
$H^3$ bound on $[0,T]$ truncated at that time. The difference
estimate gives uniform convergence in $L^2$ on the same interval.
Interpolation and $H^1(\T)\subset C(\T)$ give uniform convergence
in space and time there. For large $n$ this precludes a first
hitting time, proving convergence on all of $[0,T]$ and hence
convergence of the integrals.
\end{proof}

One sequence suffices for each datum and each $T$. The cost of
halving in Section~\ref{sec:B4} is summable at each zero, but
the total cost still counts the centers. The same dependence enters when passing
from signed primitives to absolute masses in~\eqref{B-upprimitive}
and when restarting in~\eqref{restart}. Can one bound the integral in~\eqref{approx} without counting the zeros of the approximating polynomials?

\printbibliography
\end{document}